\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.04in,bottom=1.05in,left=1.08in,right=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153455}
\definecolor{teal}{HTML}{00695F}
\definecolor{rust}{HTML}{A23F1D}
\definecolor{grayblue}{HTML}{526473}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  pdftitle={A minimum fourth color class in packing edge-colorings of subcubic graphs},
  pdfsubject={The packing edge-coloring conjecture of Gastineau and Togni}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.65em}
\newtheoremstyle{mainthm}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{mainthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\pk}{\ensuremath{(1,1,1,3)}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\res}{\operatorname{r}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\xx}{\ensuremath{X}}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\tikzset{v/.style={circle,inner sep=0pt,minimum size=4.5pt,fill=ink},
         M/.style={draw=ink,line width=.85pt},
         S/.style={draw=teal,line width=1.4pt},
         H/.style={draw=rust,line width=1.35pt,densely dashed},
         L/.style={font=\small,inner sep=2pt}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape\color{teal}Graph theory \enspace / \enspace Research manuscript\par}
\vspace{9pt}
{\LARGE\bfseries\color{ink}A minimum fourth color class in packing\\[3pt]edge-colorings of subcubic graphs\par}
\vspace{8pt}
{\large The packing edge-coloring conjecture of Gastineau and Togni\par}
\vspace{7pt}
{\normalsize Suhanraj Thirumal\quad\small\href{https://orcid.org/0009-0000-6586-3171}{ORCID 0009-0000-6586-3171}\par}
{\small 19 December 2026}
\end{center}
\begin{abstract}
We prove that a connected simple graph of maximum degree at most three
admits a \pk-packing edge-coloring unless it is the Petersen graph or
the Tietze graph. The fourth class can have minimum possible size among
all deletions making the graph three-edge-colorable, and both ends of
every edge in this class can be required to have degree three.
We use switches on a minimum partial coloring to control interactions
between its alternating odd cycles. A choice of representatives in
three stages leaves only pairs of densely linked cycles. These have a
finite reduction with 16 cases up to symmetry. We give the enumeration
rule and all local certificates. Lean~4 verifies the full existence
theorem, its optimality assertion and both exceptions. We also give
a quadratic-time conversion from any partial three-edge-coloring
to a packing with at most as many special edges as initial defects.
If deleting a set of edges leaves resistance unchanged, an optimal
packing can preserve their colors from any minimum coloring and
keep special endpoints away from one specified closed neighborhood
per remaining component centered at a vertex of degree at most two
there. In particular we can preserve all bridge colors while
protecting both ends of one bridge and one end of every other
bridge.
An infinite family of bridgeless graphs forces line-graph distance
exactly four on a linear number of pairs. We also prove a sharp
bound for gluing partial colorings across a cut of any size.
A separate census certifies optimal packings of all $1\,590\,900$
connected simple cubic graphs on 24 vertices with a bridge, up to
isomorphism. A sharp bound on resistance in terms of cycle rank
explains why exactly seven need four special edges.
\end{abstract}
\section{The result}\label{sec:main}
Graphs are finite, simple and undirected. A graph is \emph{subcubic}
if all degrees are at most three. A partial three-edge-coloring assigns
one of $X,Y,Z$ to some edges, with like-colored edges disjoint.
An uncolored edge is a \emph{defect}. The resistance $\res(G)$ is the
minimum possible number of defects. We call a coloring attaining this
minimum a \emph{minimum coloring}.

A \pk-packing edge-coloring consists of three matchings and a fourth
class, denoted by $\star$, whose distinct members have distance at least
four in the line graph. Empty classes are allowed. For distinct edges
$e,f$ one has
\begin{equation}\label{eq:distance}
 \dist_{L(G)}(e,f)=1+\min_{u\in e,\,v\in f}\dist_G(u,v).
\end{equation}
Indeed a shortest path between endpoints yields a line-graph walk, and
the successive incidences on a line-graph path give the converse bound.
Thus we must exclude endpoint distances zero, one and two.

\begin{theorem}\label{thm:main}
Let $G$ be a connected subcubic graph other than the Petersen graph $P$
and the Tietze graph $T$. There is a set $F\subseteq E(G)$ of size
$\res(G)$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G-F$ is three-edge-colorable,
\item every endpoint of an edge of $F$ has degree three in $G$, and
\item distinct edges in $F$ have line-graph distance at least four in $G$.
\end{enumerate}
\end{theorem}

Giving $F$ the fourth color proves Conjecture~1 of Gastineau and
Togni~\cite{GT}. The size assertion is sharp by the definition of
resistance. The degree restriction lets us restore deleted edges with their
colors prescribed. We will also show how to keep special edges
out of a specified neighborhood while preserving all feasible
choices of missing colors.

\subhead{Prior results}
Gastineau and Togni assume simplicity and connectedness in their
introduction. The statement just before Corollary~3.5 of their preprint
reports a computer check through order 22 with precisely the two
exceptions. There is no restriction there to snarks, to graphs with a
two-factor, or to graphs without bridges. The passage does not give a
generator audit or a collection of certificates. We use none of that
computation as a premise.

For a graph with a spanning collection of disjoint cycles (a two-factor),
the \emph{oddness} is the least number of odd cycles in a two-factor.
Theorem~3.3 of~\cite{GT} gives two radius-three classes in addition to
the three matchings for cubic graphs with a two-factor. For the single
radius-three class, Proposition~3.4 treats oddness two under conditions
on the two odd cycles, including one of length at least 13. The other
tests concern a cycle of length at least nine with a vertex of the other
cycle having its off-cycle neighbor outside the long cycle, or a cycle
of length at least five missed by the neighbors of both ends of an edge
on the other cycle. We use the off-cycle interpretation of the
length-nine condition in view of the edge count in their proof.
Proposition~3.6 treats oddness four with three of
the four odd cycles of length at least 13. Corollary~3.5 gives the
generalized Petersen graphs except $P$ and the flower snarks except $T$.
Hou, Wang and Yang~\cite[Theorem~1.2]{HWY} prove the conjecture for
claw-free cubic graphs, allowing bridges. They use the structure of such graphs and
assemble colorings along the bridge tree.

The induced-matching predecessor is due to Payan and to Fouquet and
Vanherpe~\cite{Payan,FV}. In particular, Theorem~8 of the preprint of
\cite{FV} already gives the minimum size and degree condition with
line-graph distance at least three. We use their alternating cycles and
rotation method~\cite{FV,Tools}. The change of type along a link occurs
in the proof of Lemma~6 of~\cite{FV}. Our argument also switches at a
shared neighbor, compares the numbers of defects of each type, and
uses the resulting restrictions at distance two. We include proofs of
the structural facts we need. For further background see~\cite{HLL}.

\subhead{The exceptions}
Use two cyclically numbered pentagons, with positions $i$ in the first
joined to $2i\bmod 5$ in the second, for $P$. Expanding a vertex means
replacing it by a triangle and attaching the three old edges to distinct
vertices of that triangle. Expanding any vertex of $P$ gives $T$.
The pentagon model is vertex-transitive by simultaneous rotations with
steps $1,2$ and interchange of the pentagons with a reflection of one.

In a perfect matching of $P$ the number of links between the pentagons
is odd. Three links are impossible, since the two positions left on each
pentagon would have to be adjacent on both. With five links the complement
is two pentagons. With one link, rotate it to $0,0$. On each side the
remaining matched pairs are $1,2$ and $3,4$, again leaving two pentagons
in the complement. A proper three-edge-coloring would leave only even
cycles after one color is removed. This excludes $P$, and contracting
the triangle in a three-edge-coloring would exclude $T$ as well.
Deleting a single edge of a cubic graph cannot cure this obstruction.
Indeed in a three-edge-coloring of the remainder each color misses an
even number of vertices, so the two endpoints miss the same color.

The Petersen graph has diameter two, as one sees from the two pentagons.
In $T$, write $a,b,c$ for the three old neighbors of the expanded vertex
$v$. Each edge with both endpoints old has an endpoint outside
$\{a,b,c\}$, since these neighbors are independent. Shortest paths of
length at most two in $P$ from such an endpoint to another old vertex
avoid $v$. This handles pairs of old edges and pairs consisting of an
old edge and an attachment. Two attachments are close through the
triangle. For the triangle edge at the attachments of $a,b$, every old
edge has an endpoint within two steps of it. Indeed the only old
vertices possibly farther away are the two neighbors of $c$ other
than $v$ in $P$, and they are nonadjacent. Triangle edges are also close
to all attachments. Consequently both line graphs have diameter at most
three. A fourth class of size at most one cannot suffice.

\subhead{Sharpness of the distance}
Gastineau and Togni already report four bridgeless examples of order
14 failing the corresponding assertion with distance five
\cite[after Conjecture~2]{GT}. Section~\ref{sec:sharp} gives an
infinite family. Here is a direct small example. Expand two
adjacent vertices $x,y$ of $P$, obtaining a simple cubic graph $Q$ on
14 vertices. A proper three-edge-coloring of $Q$ would contract to
one of $P$, since the three edges leaving a properly colored triangle
in a cubic graph have distinct colors. Hence at least two special
edges are needed.

The diameter of $Q$ is at most three. Two old vertices can use a path
of length at most two in $P$ with at most one internal vertex expanded.
Two triangle vertices are within three steps via the edge joining the
triangles. For a vertex on the $x$-triangle and an old vertex $v$,
lift a shortest $x,v$ path in $P$. This costs at most three steps
unless it passes through $y$. In that case $v$ is adjacent to $y$.
Starting at the end of the edge between the triangles still takes
at most three steps. From either other position go first to its old
neighbor $w$. A shortest $w,v$ path in $P$ has length at most two
and avoids $x,y$, since $P$ has no triangles. This proves the bound,
also with $x,y$ interchanged. By \eqref{eq:distance} no pair in
$Q$ reaches line-graph distance five.

\subhead{Proof outline}
We argue by a smallest counterexample to Theorem~\ref{thm:main}, always
minimizing the number of vertices. First we remove one kind of triangle.
The defects of a minimum coloring then give disjoint odd cycles of
length at least five. The proof separates direct links between cycles
from contacts through a shared outside vertex. We settle the choices
on all but isolated pairs of cycles in Section~\ref{sec:choices}.
Section~\ref{sec:dense} treats those pairs, completing the proof.
Section~\ref{sec:algorithm} turns the argument into a quadratic-time
algorithm. It can start from an arbitrary partial coloring, with no
increase in the number of defects. Sections~\ref{sec:boundary}
and~\ref{sec:root} consider prescribed colors, cuts and stronger
separation at a bridge. Section~\ref{sec:sharp} gives the sharpness
construction. Section~\ref{sec:anycut} gives a sharp bound on
the number of additional defects needed to join two partial
colorings. Section~\ref{sec:beta} proves a sharp bound on the
number of special edges and classifies the cases within one unit
of equality in cycle rank. Section~\ref{sec:checks} describes the
verification.

\begin{lemma}\label{lem:triangle}
In a smallest counterexample every triangle has two vertices with a
common neighbor outside the triangle.
\end{lemma}
\begin{proof}
Suppose the existing external neighbors are distinct. Contract the
triangle to a vertex $t$ to get a smaller connected simple subcubic
graph $H$. Then $\res(H)\leq\res(G)$. To see this, take a minimum
coloring of $G$. If the triangle is fully colored, its colored attachments
already have different colors. Otherwise at least one defect is removed,
which pays for dropping one of any repeated pair among the attachments.
The only remaining problem is three attachments of the same color $X$.
Split off the triangle, retaining the attachments with three separate
leaf ends. Interchange $X,Y$ on the two-color path starting at one
of those leaves. It contains one or two of the attachments. Now deleting
one repeated color suffices. This proves the inequality.

A solution on $H$ lifts with no new defect. Regard the three positions
at $t$ as having three distinct ordinary colors by assigning the unused
ones to any missing or special attachments for this step only. Color
each triangle edge with the color opposite it. Restore the actual
attachments. Distances cannot decrease under this expansion. A special
attachment in $H$ requires degree three at $t$, so the degree condition
is preserved. If $H=P$, the expansion is $T$, which is excluded. If
$H=T$, the twelve expansions have solutions with two special edges
as recorded in Table~\ref{tab:expand}. Two are optimal since
$\res(G)\geq\res(T)\geq2$.
\end{proof}
\section{Switches on alternating cycles}\label{sec:switches}

Complete the degrees of the original vertices by adding a separate
new leaf for each missing incidence. Write $G^+$ for this auxiliary
graph. Its resistance is $\res(G)$, since one can always color the new
edges greedily after coloring the old ones. No added edge is a defect
in a minimum coloring, by the same argument. Distances between old
vertices are unchanged. Throughout the proof a \emph{leaf} means one
of these new vertices.

\begin{lemma}[Alternating cycles]\label{lem:rotation}
In a minimum coloring the defects form a matching. Each defect belongs
to an odd cycle consisting of the defect and a path alternating between
two colors. Such cycles for distinct defects are vertex-disjoint. Every
edge incident with a vertex of such a cycle but outside its edge set
has the third color, the \emph{type} of that cycle. We may put the defect
on any cycle edge, with either order of the two alternating colors, and
do this independently on all the cycles.
\end{lemma}

\begin{proof}
If two defects $uv,uw$ meet at $u$, its third edge must be colored,
say $X$, since otherwise $uv$ could be colored. Both $v,w$ must see
$Y,Z$ or again a defect can be filled. The $X,Y$ path starting at $u$
can end at at most one of $v,w$, both of which have $X,Y$-degree one.
Swap along it and use $X$ on the defect to the other vertex.

Thus both endpoints of a defect see two colors, and their missing
colors must differ. Call the common color $X$ and the missing colors
$Y,Z$. The two endpoints must be the ends of one $Y,Z$ path, since
otherwise a swap on one component makes their missing colors agree.
The path has even length since its end edges have different colors.
Together with the defect it gives the asserted cycle $C$.

No other defect touches $C$. Indeed each internal path vertex has
both alternating colors, so any third edge there is either $X$ or
uncolored. Consequently we may move the defect to any edge of $C$
and alternate the rest. Moving it to touch another defect would
contradict the matching property. This also proves the assertion about
the third color, including on chords.

Suppose two cycles meet. Starting at a defect on one, move that defect
one edge at a time to the first edge entering the other cycle. In a
single step put the color of the next edge on the old defect and clear
the next edge. This is legitimate by alternation. The path of moves
ends upon first contact, so no edge of the other cycle changes. The
latter is still an alternating cycle with its old defect and now has
another defect touching it, a contradiction. Disjointness gives
independence of the rotations.
\end{proof}

Call these the \emph{defect cycles}, and their vertices \emph{positions}.
Every position has one \emph{spoke}, the incident edge outside the cycle.
A chord is a spoke at both ends. By Lemma~\ref{lem:triangle}, a triangular
defect cycle would have two spokes of its type meeting at one outside
vertex. Hence every defect cycle has length at least five.

\subsection{Three ways to change a type}

A \emph{link} is a spoke joining different defect cycles. Its cycles
necessarily have the same type. A \emph{center} is a vertex outside all
defect cycles joined to positions of at least two of them. The positions
meeting there have pairwise different types, since their spokes have
different colors. A position is \emph{linked}, \emph{shared}, or
\emph{marked} according as its spoke leads to another defect cycle, to
a center, or to a leaf. All other positions are \emph{neutral}. In
particular both ends of a chord are neutral. Marks are exactly the
positions of degree two in $G$.

Suppose a position $p$ of type $A$ has its spoke changed from $A$ to
$B$. Here $A,B,C$ denote the three colors in some order. Prepare for
the change by placing the defect at $pq$ on the cycle, with $B$ missing
at $p$ and $C$ missing at $q$. This is possible by
Lemma~\ref{lem:rotation}. After the change the missing colors are $A,C$,
so the new type is $B$. We use this operation in three situations.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At a mark, change the leaf edge to either other color.
\item On a link, prepare both ends for the same change and recolor the
link. Both types change together.
\item At a center, prepare two positions for each other's color and
interchange their spoke colors. Any third spoke at the center is
unchanged. The two types are exchanged.
\end{enumerate}
Each operation preserves the number of defects. Only the participating
defect cycles can change. In particular the old alternating path of
every other defect remains its alternating path. On a participating
cycle the new cycle still contains the switching position $p$ and
\emph{both} its old neighbors. Indeed the old cycle edge other than
$pq$ at $p$ still has color $C$ and hence lies on the new alternating
path. The new spoke at $q$ is its old cycle edge of color $B$.
The old spoke of color $A$ at $q$ belongs to the new cycle.
This last observation will transfer information between cycles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\u/\st/\title in {0/A/0/before,7/B/1/after}{
 \begin{scope}[xshift=\dx cm]
 \draw[M] (0,0) -- (1.45,0);
 \draw[H] (1.45,0) -- (3,0);
 \draw[S] (1.45,0) -- (1.45,1.12);
 \ifnum\st=0
   \draw[M] (3,0) -- (4.45,0);
   \draw[S] (3,0) -- (3,1.12);
 \else
   \draw[S] (3,0) -- (4.45,0);
   \draw[M] (3,0) -- (3,1.12);
 \fi
 \foreach \x in {0,1.45,3,4.45}{\node[v] at (\x,0) {};}
 \node[L,below] at (1.45,-.11) {$p$};
 \node[L,below] at (3,-.11) {$q$};
 \node[L,above] at (.72,0) {$C$};
 \node[L,above] at (3.73,0) {$B$};
 \node[L,left,text=teal] at (1.45,.82) {$\u$};
 \node[L,right] at (3,.82) {$A$};
 \node[L,above,text=rust] at (2.22,.04) {$\star$};
 \node[L] at (2.22,-.8) {\title};
 \end{scope}
}
\draw[-{Stealth[length=2.2mm]},draw=grayblue,thick] (5,0) -- (6.43,0);
\end{tikzpicture}
\caption{Changing a spoke at $p$. Dashed, thin and thick segments
show the defect, the alternating path and the spokes, respectively.
The new path uses colors $A,C$ and reaches $q$ by the vertical edge.}
\label{fig:switch}
\end{figure}

\subsection{Spacing rules}

The next rules hold for \emph{every} minimum coloring under consideration.
This is essential because we will apply them again after a switch.

\begin{lemma}\label{lem:adj}
The following restrictions hold on each defect cycle.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Two adjacent linked positions lead to the same other cycle.
Their images there are nonadjacent.
\item A marked position has only neutral neighbors. A linked position
has no shared neighbor.
\item If two consecutive positions are shared, their centers each meet
just two defect cycles. The other cycles at these two centers have the
same type.
\end{enumerate}
\end{lemma}
\begin{proof}
For two consecutive positions on a cycle of type $A$, put the defect
on their common edge. If their spokes can be changed to $B,C$, in
either prescribed order, we can arrange the missing colors accordingly
and fill the defect with $A$. Changes on other cycles here require
only a rotation followed by changing the indicated spoke. Thus we
obtain a contradiction whenever the two changes can be supported on
distinct other cycles or on private leaf edges.

In particular links to different cycles are impossible. If two links
join adjacent pairs, place both defects on these pairs. Change one link
to $B$ and the other to $C$, with compatible orders on both cycles,
and fill both defects with $A$. This proves (a). A leaf permits either
change, as does a link with a prepared far end. A shared position
permits a change to the type of any other cycle at its center by the
spoke interchange. This other cycle differs in type from a link target.
These facts give (b). In (c) the centers are distinct, since two
$A$-spokes cannot meet. If we could choose different other types at
the centers, the supporting cycles would be distinct and both changes
could be made. Hence each center offers the same single other type.
\end{proof}

\begin{lemma}\label{lem:two}
At distance two along a defect cycle, two linked positions cannot lead
to different cycles. A mark cannot be two steps from a link or another
mark.
\end{lemma}
\begin{proof}
Let $p,q,r$ be consecutive on a cycle of type $A$. Suppose $p$ is
linked or marked. Suppose also that $r$ is linked to a cycle $D$
different from any target at $p$, or that $r$ is marked. Switch at $p$
to type $B$ using the defect $pq$. In the new cycle the edge $qr$ is
a spoke of color $B$, while $p$ is still linked or marked. If $r$ was
linked, its link to the unchanged cycle $D$ still has color $A$. Thus
$r$ is off the new cycle, as otherwise its edge of color $A$ would be
a cycle edge entering $D$. It is also off every other cycle. Indeed
it was off the unchanged ones, and the only other possibly changed
cycle has type $B$, giving the same contradiction. Hence $r$ is a
center, contrary to Lemma~\ref{lem:adj}(b) at $p,q$.

If $r$ was marked, it is off the new cycles because its edge of color
$A$ goes to a leaf. We can now interchange the colors of $qr$ and
that leaf edge at $r$, changing the spoke of $q$ from $B$ to $A$.
To see the contradiction explicitly, rotate the new cycle with defect
$pq$ so that $q$ misses $A$ and $p$ misses $C$. Change the spoke at
$p$ to $C$, preparing the new link target if necessary. Make the
interchange at $r$ and fill $pq$ with $B$. The interchange is possible
because $r$ is outside the participating cycles. This reduces the
number of defects.
\end{proof}

\subsection{Ordering the three types}
Give the types $X,Y,Z$ ranks $2,1,0$, respectively. Among all minimum
colorings choose one maximizing the sum of the ranks of its defects.
All subsequent choices refer to this fixed coloring.

\begin{lemma}\label{lem:rank}
All linked or marked positions have type $X$. In a run of at least two
consecutive shared positions meeting cycles of lower type, all meetings are
with one and the same lower cycle.
\end{lemma}
\begin{proof}
At a link or mark of lower type a change to $X$ improves the choice.
For the second assertion it is enough to consider two consecutive
positions $p,q$ of type $A$ that meet cycles of type $B$ lower than
$A$. Suppose the latter cycles are different. Put the defect of the
$A$-cycle away from both positions and arrange that $pq$ has color $B$.
The path from one lower cycle through the first center, $p,q$ and the
second center to the other lower cycle has successive colors
$B,A,B,A,B$. At its two ends arrange incident defects missing $A$
there. Interchanging $A,B$ on the path promotes both lower cycles to
type $A$, without changing the type of the defect on the original
cycle. This increases the sum of the ranks, a contradiction.
\end{proof}

The following implication is the main use of the switch at a center.
It controls two consecutive positions of a lower cycle even if they
meet \emph{different} higher cycles.

\begin{lemma}\label{lem:transfer}
Let consecutive positions $u,v$ on a lower cycle $L$ meet distinct
$X$-cycles $D,C$ at centers $z,w$, respectively. Write $d\in D$
for the position at $z$. If $d$ is two steps along $D$ from a link
to $A$, then $A=C$. It cannot be two steps from a mark.
\end{lemma}
\begin{proof}
Interchange the spokes of $L$ and $C$ at $w$, using $uv$ as the defect
on $L$, prepared at $v$. The new cycle $L'$ has type $X$. As in
Figure~\ref{fig:switch}, the old spoke $uz$ now belongs to $L'$.
Consequently $dz$ is a direct link from $D$ to $L'$. The cycle $D$
is unchanged. A mark there stays a mark, and if $A\ne C$ then $A$
and its link to $D$ stay unchanged as well. Since $L'$ and any such
$A$ are cycles of distinct defects, Lemma~\ref{lem:two} gives both
assertions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\old/\new/\st in {0/X/B/0,7.45/B/X/1}{
 \begin{scope}[xshift=\dx cm]
 \draw[M] (-.2,2.36)--(1.95,2.36);
 \draw[H] (3.2,2.36)--(4.25,2.36);
 \draw[M] (4.25,2.36)--(5.35,2.36);
 \draw[S] (.9,2.36)--(.9,1.18);
 \draw[S] (4.25,2.36)--(4.25,0);
 \draw[H] (.9,0)--(4.25,0);
 \draw[M] (4.25,0)--(5.35,0);
 \ifnum\st=0
   \draw[M] (-.2,0)--(.9,0);
   \draw[S] (.9,0)--(.9,1.18);
   \draw[S] (.9,1.18)--(-.2,1.18);
   \node[L,below] at (2.58,-.63) {Before, $u,v\in L$};
 \else
   \draw[S] (-.2,0)--(.9,0);
   \draw[M] (.9,0)--(.9,1.18)--(-.2,1.18);
   \node[L,below] at (2.58,-.63) {After, $u,v,z\in L'$};
 \fi
 \foreach \x in {.9,4.25}{\foreach \y in {0,1.18,2.36}{\node[v] at (\x,\y) {};}}
 \node[L,above] at (.9,2.48) {$d\in D$};
 \node[L,above] at (4.25,2.48) {$c\in C\ifnum\st=1 '\fi$};
 \node[L,right] at (1,1.18) {$z$};
 \node[L,left] at (4.15,1.18) {$w$};
 \node[L,below] at (.9,-.11) {$u$};
 \node[L,below] at (4.25,-.11) {$v$};
 \node[L,right,text=teal] at (.97,1.8) {$X$};
 \node[L,right] at (.97,.59) {$B$};
 \node[L,left,text=teal] at (4.17,1.8) {$\old$};
 \node[L,left,text=teal] at (4.17,.59) {$\new$};
 \node[L,above,text=rust] at (2.58,.06) {$\star$};
 \end{scope}
}
\draw[-{Stealth[length=2mm]},draw=grayblue,thick] (5.8,1.18) -- (6.8,1.18);
\end{tikzpicture}
\caption{Transfer at $w$. The lower type was $B$. The defects at $c$
and $v$ stay fixed while we exchange the two indicated colors at $w$.
The edge $dz$ keeps color $X$ and becomes a link because $z$ now
lies on the cycle through $uv$.}
\label{fig:transfer}
\end{figure}
\section{Choosing the defect edges}\label{sec:choices}

We want one edge of each defect cycle, avoiding marks. Two choices
on different cycles can interfere only in the following ways.
\begin{itemize}
\item A link joins a chosen endpoint on one cycle to a chosen endpoint
or its cycle neighbor on the other.
\item Two chosen endpoints use spokes to the same center.
\end{itemize}
Indeed these account for every path of length at most two between
the endpoints. An intermediate vertex on a cycle has only one spoke.
In particular a path consisting of two spokes of different cycles
must pass through a center. We say a choice \emph{uses} a center if one
of its endpoints meets that center.

Call a cycle \emph{dense} if each of its edges has a linked endpoint.
All its links go to a unique partner by Lemmas~\ref{lem:adj}
and~\ref{lem:two}, since successive linked positions are one or two
steps apart. A dense cycle has neither marks nor shared positions.
In particular, a pair of dense partners has no interaction with any
other cycle and can be set aside. The other cycles that are not dense
will be called \emph{sparse}.

\begin{prop}\label{prop:selection}
Outside the pairs of dense partners we can choose one edge per cycle,
avoiding marks and all interference.
\end{prop}

\begin{proof}
We first arrange the choices on sparse $X$-cycles. Some can be made
immediately. Some offer alternatives which we will decide later. We
describe the alternatives first.

\subhead{Choices with alternatives}
Suppose on a cycle of type $A$ we have a maximal run of at least two
consecutive shared positions meeting cycles of lower type. By
Lemmas~\ref{lem:adj} and~\ref{lem:rank} all their centers meet just two
cycles, this one and a single lower cycle $L$. Different positions of
the run have different centers, since their spokes have the same color.
For a proper run with neutral positions just before and after it, we
can choose either boundary edge from a neutral position to an end of
the run. This needs just one of two specified centers. On $L$ the
corresponding positions are distinct. We forbid the edge between them
if they are consecutive on $L$. That single prohibition ensures that
at least one alternative remains after $L$ chooses. If the run fills
the whole higher cycle, wait for $L$ to choose. It uses at most two of
the centers, so the higher cycle, of odd length at least five, has an
edge avoiding both. This last case creates no prohibition.

On any lower cycle, the edges forbidden by such pairs of alternatives
form a matching. Indeed each position has a single spoke, the centers
in the alternatives involve just the two stated cycles, and each
higher cycle makes only one request.

\subhead{The first choices on sparse \xx-cycles}
We distinguish three cases.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If there is a mark, take the edge joining the first two positions
after one mark in either direction. By the spacing rules the first
is neutral and the second is neither linked nor marked. If the second
is shared, this choice uses a center two steps from the mark.

\item Suppose there are no marks and at most one linked position.
If there are consecutive shared positions, we use the choices with
alternatives above. A proper run has neutral neighbors since a shared
position has no linked neighbor. Otherwise the shared positions
together with the possible linked position form an independent set.
Its complement must contain an edge, since the cycle is odd. This
gives two consecutive neutral positions.

\item Suppose there are no marks and at least two links. Call such
a sparse cycle \emph{active}. For any specified link partner $A$, we
can find a position $p$ linked to $A$ followed by two consecutive
unlinked positions $q,r$. If there is just one partner, take the start
of a gap of length at least two, using sparsity. If there are several
partners, take the last link to $A$ before the next link to a different
partner in cyclic order. The spacing rules give the gap. Choose $qr$.
Here $q$ is neutral and only $r$ can use a center. Record an arrow from
the active cycle to $A$.
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.12cm,y=1cm]
\draw[M] (0,0)--(4,0);
\draw[S] (1,0)--(1,1.15);
\draw[M] (.35,1.15)--(1.65,1.15);
\draw[S] (3,0)--(3,1.15)--(4,1.15);
\draw[M] (3.6,1.55)--(4.4,.75);
\draw[H] (2,0)--(3,0);
\foreach \x in {1,2,3}{\node[v] at (\x,0) {};}
\foreach \x in {1,3,4}{\node[v] at (\x,1.15) {};}
\foreach \x/\lab in {1/p,2/q,3/r}{\node[L,below] at (\x,-.11){$\lab$};}
\node[L,above] at (1,1.2){$A$};
\node[L,above] at (3,1.2){$z$};
\node[L,right] at (4.17,1.22){$L$};
\node[L] at (2.15,-.88){(a) A fixed choice};
\begin{scope}[xshift=6.9cm]
\draw[M] (0,0)--(4,0);
\draw[H] (0,0)--(1,0) (3,0)--(4,0);
\draw[M] (1,1.5)--(3,1.5);
\foreach \x in {1,2,3}{
  \draw[S] (\x,0)--(\x,1.5);
  \node[v] at (\x,.75) {};\node[v] at (\x,1.5) {};
}
\foreach \x in {0,1,2,3,4}{\node[v] at (\x,0) {};}
\node[L,above] at (1,1.61){$u$};
\node[L,above] at (3,1.61){$v$};
\node[L,right] at (3.12,1.5){$L$};
\node[L] at (2,-.88){(b) Two alternatives};
\end{scope}
\end{tikzpicture}
\caption{Dashed segments indicate candidate edges. In (a) the link at
$p$ witnesses the use of $z$. In (b) either end of the run will do.
Here $u,v$ are nonconsecutive on $L$, so there is no forbidden edge.}
\label{fig:options}
\end{figure}

\subhead{Arranging the arrows}
We can assign to each active cycle a distinct incident link.
For a direct proof take any two candidate links at each active cycle.
Form a graph on the resulting incidences. Pair the two incidences at
each active cycle, and also pair the two incidences of any link
nominated at both ends. These two matchings have a bipartite union,
since each circuit alternates between the matchings. Either side of
a bipartition therefore chooses one incidence at each active cycle and
at most one per link. Equivalently, Hall's condition holds because
any $k$ active cycles have at least $2k$ incidences and each link
accounts for at most two.

Point each active cycle toward the partner on its assigned link.
The actual gap in case (3) may use another link to that partner.
Mutual arrows can now occur only between cycles joined by at least
two links.

If two cycles $D,A$ with mutual arrows both use centers in case (3),
keep the choice $qr$ on $D$. The only linked position adjacent to $q$
or $r$ is $p$, because $r$ is shared. Write $p'$ for the mate of $p$
on $A$. On $A$ choose instead a cycle edge incident to a \emph{different}
link to $D$, avoiding $p'$. One of the two incident edges always works.
This edge has no shared or marked endpoint. All links at its endpoints
or their cycle neighbors go to $D$, by Lemmas~\ref{lem:adj}
and~\ref{lem:two}. It cannot interfere with $qr$, since it avoids $p'$.
Thus this replacement affects no other choice. Mutual pairs are disjoint.

All fixed choices using centers now have a witness two steps back,
either a mark in case (1) or a link in case (3). In the latter case
call its target the \emph{witness partner}. No two fixed uses have
each other as witness partners. Apart from the replacement edges,
all choices so far avoid linked positions, so they cannot interfere
with one another through links. A dense cycle whose partner is sparse
can now be dealt with. An edge avoiding linked positions on the sparse
partner has at most two links at its two outer neighbors. On the dense
cycle just avoid the at most two mates of these positions. There is
an edge left since the cycle has length at least five. If the sparse
partner uses a replacement edge, that edge can interact only with its
specified active partner, so any dense-cycle edge works. We can wait
for the sparse choice to be final, as a dense cycle uses no center.

\subhead{Blocked positions on the two lower types}
On each $Y$- or $Z$-cycle block every position whose center has a fixed
use on an $X$-cycle. There is at most one fixed use per $X$-cycle.
Two consecutive blocked positions would therefore involve distinct
$X$-cycles. Applying Lemma~\ref{lem:transfer} in both directions would
rule out marks as witnesses and would force mutual witness partners.
Consequently the blocked positions are independent on each lower cycle.

There is a second consequence. A forbidden edge arising from alternatives
on an $X$-cycle $C$ cannot have blocked positions on \emph{both} flanks,
that is, immediately before and after the edge. For if a blocked position
on one flank comes from $D$, then $D\ne C$ and
Lemma~\ref{lem:transfer} forces its witness partner to be $C$. But
$C$ is in case (2) and has at most one link. Thus only one $D$ can
do this, and it has only one fixed center use. That center meets the
given lower cycle at most once. The two flanks are distinct because
the cycle has length at least five.

\subhead{Completing the choices}
On a $Y$-cycle let $J$ be the positions meeting a $Z$-cycle at a center.
A position of $J$ cannot be next to a position meeting an $X$-cycle,
by Lemma~\ref{lem:adj}(c). In particular it cannot be next to a blocked
position or to the endpoint of a forbidden edge. A center on all three
types may put a single position in both $J$ and the blocked set.

If two positions of $J$ are consecutive, a maximal such run has only
two-cycle centers and a single $Z$-partner. In the proper-run case its
outside neighbors are neutral, since there are no marks or links on
a $Y$-cycle. Use the choices with alternatives. These choices avoid
all centers meeting $X$. Otherwise $J$ together with the blocked positions
is independent. We claim there is an edge avoiding this union that is
not forbidden. When the union is empty, a matching cannot forbid every
edge. Otherwise, oddness gives a run of at least two available positions.
Three consecutive available positions suffice since the forbidden edges
form a matching. A maximal run of length two could fail only if its
edge is forbidden. Neither flank could belong to $J$, so both would
be blocked, which was just excluded.

On a $Z$-cycle the same argument applies with $J$ empty. Include the
additional forbidden edges arising from choices on $Y$. They are part
of the same matching, since each center used for alternatives meets
just two cycles. Such a new forbidden edge cannot even have one
blocked flank, by Lemma~\ref{lem:adj}(c) with other types $Y$ and $X$.

Finalize the choices in the order $Z,Y,X$. Each pair of alternatives
can now take an unused center. Each deferred whole cycle can avoid
the at most two used centers of its partner. A three-cycle center cannot
be used twice, since a fixed use blocks both other positions, and a
$Y$-choice always avoids three-cycle centers. Finally make any pending
dense choices. This proves the proposition.
\end{proof}
\section{Pairs of dense cycles}\label{sec:dense}

Let $U,V$ be dense partners of lengths $n\le m$. They are both of
type $X$, have no marks, and have no links to other cycles. In
particular all their vertices have degree three in $G$. An unlinked
position is called a \emph{port}. Its spoke is either a chord of the
same cycle or an edge leaving $U\cup V$. All such edges have color
$X$. No two edges leaving the union have the same external endpoint.

The following count also appears in the proof of Proposition~3.4
of~\cite{GT}. A fixed edge of $U$ can rule out at most twelve edges of $V$.
Each of its two endpoints can have a link ruling out four edges,
and each of its two outside cycle neighbors can have a link ruling
out two. By the interference test in Section~\ref{sec:choices}
these are all possibilities. Thus we may choose separated
representatives whenever $m\ge13$.

\subsection{The finite lemma}
For the remaining pairs number the positions on each polygon cyclically
starting at zero, with one link from $0$ to $0$. Use a word
$p_0\cdots p_{n-1}$ in which $p_i$ is the mate of $i$ on $V$, or
a dash if $i$ is unlinked. The symbol \texttt{a} stands for 10.
Write $I(j)=\{j-1,j\}$ and $B(j)=\{j-2,j-1,j,j+1\}$ modulo $m$,
with $I(-)=B(-)=\varnothing$. Index an edge by the first position
in the forward order. The forbidden indices on $V$ for edge $i,i+1$
on $U$ are given modulo $m$ by
\begin{equation}\label{eq:cover}
 I(p_{i-1})\cup B(p_i)\cup B(p_{i+1})\cup I(p_{i+2}).
\end{equation}
A chord cannot contribute a shorter route here, since neither end
of a chord has another spoke.

\begin{lemma}[Finite lemma]\label{lem:finite}
If no pair of cycle edges is separated, the word is one of the rows of
Table~\ref{tab:dense}, up to independent rotations and reflections and,
for $n=m$, interchange of the cycles.
\end{lemma}
\begin{proof}
We give an enumeration with 499 prefixes, including the four roots.
For $m\geq9$ the word has no dash. Indeed, if $p_i$ is a dash then
\eqref{eq:cover} for $i,i+1$ has size at most $2+4+2=8$.
For any $m$, there is a consecutive pair of linked positions on $U$,
since $U$ has odd length and there are no consecutive dashes.
Among such pairs let $d$ be the least cyclic distance between their
images on $V$. Thus $2\leq d\leq\lfloor m/2\rfloor$ by
Lemma~\ref{lem:adj}(a). Rotations and a reflection let us begin
with $0,d$. Call a join of two symbols legal if at most one is a
dash and, when neither is a dash, their cyclic distance is at least $d$.

Here is a short rule for extending a prefix ending in $a,b,c$.
Compute the set of indices still missing from the window,
\[
       R=(\mathbb Z/m\mathbb Z)\setminus\bigl(I(a)\cup B(b)\cup B(c)\bigr).
\]
A next symbol $x$ must supply $R\subseteq I(x)$. Thus each
$j\in R$ restricts $x$ to the two possibilities $j,j+1$.
For example at $m=11$ the suffix $0,3,6$ leaves $R=\{8,9\}$,
forcing the symbol $9$.

For each $m=5,7,9,11$ start a single tree at $[0]$, with children
$[0,d]$ for the values above. Apply the following steps at each
prefix $p$ of length $\ell\geq2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $\ell$ is odd and $\ell\geq5$, test $n=\ell$. Record the word if
the last-to-first join is legal, the unused positions of $V$ have
no cyclically consecutive pair, and the three four-slot windows
across the join all cover.
\item Whether or not a word was recorded, stop the branch at $\ell=m$.
Otherwise append in turn each unused number and, for $m\leq7$,
also a dash. Keep only legal joins, and for $\ell\geq3$ impose all
restrictions from $R$ above. Visit the surviving children.
\end{enumerate}
Every interior window is checked once, when its last slot is added.
All rejections in step (2) are permanent. The closing tests in step
(1) affect only the current length. Hence every word in question
has a representative among those recorded.

For ease of checking, the following are the tree sizes at successive
depths and the numbers recorded at odd lengths $5,7,\ldots,m$.
\[
\begin{array}{c@{\qquad}l@{\qquad}l}
m&\text{prefix counts from depth 1}&\text{recorded}\\ \hline
5&1,1,2,5,9&4\\
7&1,2,6,15,29,55,72&6,27\\
9&1,3,9,16,25,50,61,57,30&2,6,19\\
11&1,4,16,8,4,4,3,3,2,2,2&0,0,0,2
\end{array}
\]
To compare words, take any link $(s,t)$ and replace each link
$(i,j)$ by $(\epsilon(i-s)\bmod n,\eta(j-t)\bmod m)$ for independent
signs $\epsilon,\eta$. Also exchange the two coordinates in the
equal-length case if desired. Expanding the 66 recorded words this
way gives exactly the same set as expanding Table~\ref{tab:dense}.
The count column gives the number of distinct words per row with
a link from 0 to 0. There are 310 in all. Section~\ref{sec:checks}
describes independent checks without the minimization of $d$.
\end{proof}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rrlrl l@{}}
\toprule
$n$&$m$&Word&Count&Case&Certificate without chords\\
\midrule
5&5&\texttt{0-142}&8&$\mathrm{R}$&\texttt{12032202010121}\\
5&5&\texttt{02413}&2&$P$&identity\\
5&7&\texttt{02415}&10&$\mathrm{O}$&\texttt{20101102101201222}\\
5&7&\texttt{02513}&10&$\mathrm{R}$&\texttt{30102010210212221}\\
5&7&\texttt{02514}&10&$\mathrm{O}$&\texttt{20101102101201222}\\
5&9&\texttt{03715}&10&$\mathrm{S}$&\texttt{2121032123121210002}\\
7&7&\texttt{0-25-14}&40&$\mathrm{S}$&\texttt{1213120121201230201}\\
7&7&\texttt{0-25164}&48&$\mathrm{O}$&\texttt{21010211012102022210}\\
7&7&\texttt{0241635}&28&$\mathrm{O}$&\texttt{210201002101021021122}\\
7&7&\texttt{0246135}&4&$\mathrm{O}$&\texttt{210201002101021021122}\\
7&9&\texttt{0247136}&14&$\mathrm{O}$&\texttt{02102020202120121102111}\\
7&9&\texttt{0257136}&14&$\mathrm{O}$&\texttt{02102020202120121102111}\\
9&9&\texttt{024715836}&36&$\mathrm{O}$&\texttt{201010201102010102012222112}\\
9&9&\texttt{025714836}&36&$\mathrm{O}$&\texttt{201010201102010102012222112}\\
9&9&\texttt{026835174}&36&$\mathrm{O}$&\texttt{210201010012010102102112222}\\
11&11&\texttt{0369147a258}&4&$\mathrm{O}$&\texttt{210121021011212101010200220021022}\\
\bottomrule
\end{tabular}
\caption{All dense words without separated representatives, up to the
stated symmetries. The count fixes one link at $0,0$. The codes
$\mathrm O,\mathrm S,\mathrm R$ denote ordinary coloring, local packing,
and reduction at a two-edge cut.}
\label{tab:dense}
\end{table}

\subsection{Reading and checking the certificates}
For the local graph label the vertices of $U$ by $0,\dots,n-1$ and
those of $V$ by $n,\dots,n+m-1$. In each color string read the $n$
cycle edges of $U$ first, then the $m$ cycle edges of $V$, both in
forward cyclic order starting at position zero. Next read the links in
increasing order of their $U$-ends. Finally read any listed chords in
the order shown. Digits $0,1,2,3$ mean $X,Y,Z,\star$, respectively.

\begin{itemize}
\item In an $\mathrm O$ row the string uses ordinary colors alone. At
every port the two colors avoid $0$, so any chords can keep color $0$
and the edges leaving the pair can keep their colors.
\item In an $\mathrm S$ row there are at most two special edges. For
additional chords use Table~\ref{tab:chords} instead, still keeping
color $0$ on the edges leaving the pair. The chord options are just
matchings within the set of ports of each polygon. For \texttt{03715}
these sets are empty and $\{7,9,11,13\}$. For \texttt{0-25-14} they
are $\{1,4\}$ and $\{10,13\}$.
\item For either $\mathrm R$ row without chords use boundary colors
$0,1$ at the two ports in increasing vertex order. The single
special edge has both endpoints at distance at least two from both
ports. In \texttt{0-142} it is $3,4$ and the ports are $1,8$.
In \texttt{02513} it is $0,1$ and the ports are $9,11$.
\end{itemize}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Word&Chords&Certificate\\
\midrule
\texttt{03715}&$(7,9)$&\texttt{21010012101212103223}\\
\texttt{03715}&$(7,11)$&\texttt{01012010121012122202}\\
\texttt{03715}&$(7,13)$&\texttt{20121120212102012001}\\
\texttt{03715}&$(9,11)$&\texttt{21010012101012102222}\\
\texttt{03715}&$(9,13)$&\texttt{21020021202102102111}\\
\texttt{03715}&$(11,13)$&\texttt{20210212310203111021}\\
\texttt{03715}&$(7,9), (11,13)$&\texttt{201011020102020132231}\\
\texttt{03715}&$(7,11), (9,13)$&\texttt{101021010201020222121}\\
\texttt{03715}&$(7,13), (9,11)$&\texttt{201011020101020122212}\\
\texttt{0-25-14}&$(1,4)$&\texttt{10101021012012022212}\\
\texttt{0-25-14}&$(10,13)$&\texttt{12012121202102012001}\\
\texttt{0-25-14}&$(1,4), (10,13)$&\texttt{120121212021020120001}\\
\bottomrule
\end{tabular}
\caption{Certificates for the $\mathrm S$ rows with chords. Chords
are listed in the global vertex numbering within the pair.}
\label{tab:chords}
\end{table}

All these statements can be verified by comparing incident digits at
each vertex, including the prescribed boundary digits. For a pair of
special edges, form for each edge the union of the closed neighborhoods
of its endpoints in the displayed graph, including any chords. The two
sets must be disjoint, equivalently \eqref{eq:distance}. This is a
complete local check. A path of at most two steps leaving and returning
to the pair would need a common external endpoint of two leaving
edges. And there is no path of at most two steps to another defect
cycle, because a dense pair has no outside links or shared positions.

\subsection{The two-edge cut and the exceptions}
The row \texttt{02413} is the pentagon description of $P$.
In \texttt{02513} the only possible chord is $9,11$, and adding it
gives $T$. For an explicit isomorphism expand vertex $0$ of $P$,
assigning its neighbors in increasing order to $0,10,11$ respectively.
The images of vertices $0$ through $11$ of the chorded row in that model
are
\[
 8,\ 9,\ 5,\ 6,\ 7,\ 4,\ 3,\ 2,\ 1,\ 0,\ 11,\ 10.
\]
Both exceptional rows with all degrees filled would constitute the
entire graph by connectedness. The two ports of \texttt{0-142} lie on
opposite cycles, so an edge joining them would already have been counted
as a link.

\begin{lemma}\label{lem:twoport}
An unchorded $\mathrm R$ row cannot occur in a smallest counterexample
with the fixed minimum coloring.
\end{lemma}
\begin{proof}
The two leaving edges have distinct outside endpoints $s,t$ because
both have color $X$. Replace all the vertices of the pair by one new
vertex $b$ and the leaving edges by $sb,tb$. The smaller graph $H$
is connected, simple and subcubic. It is neither exception since $b$
has degree two. The old partial coloring drops two internal defects.
Keeping just one of the two $X$-edges at $b$ therefore gives
\[
                 \res(H)\le\res(G)-1 .
\]
In the solution on $H$ guaranteed by minimality, both edges at $b$
are ordinary and have distinct colors. Permute the ordinary colors
of the local $\mathrm R$ certificate to agree, then insert the pair.
Distances among special edges outside cannot decrease, by contraction
back to $H$. Every path from the new special edge to an outside
endpoint must reach a port and take at least one more step. Its length
is at least three by the certificate. All the inserted vertices had
degree three in $G$. This gives the required solution with at most
$\res(H)+1\le\res(G)$ special edges.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:selection} and rotate each of its cycles
to put its defect at the chosen edge. On each dense pair use separated
representatives if possible. Otherwise Lemma~\ref{lem:finite} and the
certificates give an ordinary or packing coloring, since the exceptions
and the $\mathrm R$ rows have just been disposed of. All changes agree
on the edges leaving their parts. There are no new interactions across
parts. Delete the added leaves and assign $\star$ to all remaining
defects. Marks were avoided and the dense pairs contain no marks.
The number of special edges is at most the original number of defects.
It is at least $\res(G)$ by definition, so equality holds. This
contradicts the assumed counterexample.
\end{proof}

\subhead{Expansion certificates}
Table~\ref{tab:expand} supplies the small check used in
Lemma~\ref{lem:triangle}. Use the model of $T$ just given. To expand
$i$, attach its old neighbors in increasing order to $i,12,13$ and
make those three vertices a triangle. Here the color digits are read
in lexicographic order of \emph{all} edges, smaller endpoint first.
The same incidence and closed-neighborhood checks apply.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}r l @{\hspace{2.4em}} r l@{}}
\toprule
$i$ & Coloring & $i$ & Coloring\\
\midrule
0 & \texttt{023122010202101032110} & 6 & \texttt{123200123010212112200}\\
1 & \texttt{012320211202301021100} & 7 & \texttt{012210112230211320100}\\
2 & \texttt{021123202121123010100} & 8 & \texttt{021120221012030132100}\\
3 & \texttt{123201032012012211200} & 9 & \texttt{132021202120121023100}\\
4 & \texttt{021210112231320201010} & 10 & \texttt{203100212320121201210}\\
5 & \texttt{132021202211320101010} & 11 & \texttt{130022101213210102210}\\
\bottomrule
\end{tabular}
\caption{Optimal colorings of the twelve labeled expansions of $T$.}
\label{tab:expand}
\end{table}
\section{Constructing a packing}\label{sec:algorithm}

Finding a minimum partial coloring is a separate optimization problem.
The existence proof also gives the following conversion, which does
not require finding such a coloring.

\begin{theorem}\label{thm:algorithm}
There is an $O(n^2)$-time algorithm which, given an $n$-vertex graph
$G$ as in Theorem~\ref{thm:main} and any proper partial three-edge-coloring of
$G$ with $k$ defects, produces a \pk-packing edge-coloring with at most
$k$ special edges, all with both endpoints of degree three.
\end{theorem}

In particular we may start with every edge uncolored. If we have a
minimum partial coloring, the conversion attains the minimum.
We do not require it to keep prescribed colors.

\begin{proof}
Pad by leaves and color their edges. Keep those leaves during reductions.
They are precisely the extra incidences needed at the vertices of the
current subcubic graph. Apply the triangle reduction of
Lemma~\ref{lem:triangle} whenever possible. Its projection argument
works for the supplied coloring and gives a partial coloring of the
smaller graph with no more defects.
Recurse and lift. If the smaller graph is $T$, the projection shows
that the input budget is at least two, so use the expansion table.
The case $P$ would make the input $T$.

Any blank leaf edge after projection can be filled immediately.
When there is no such triangle, run the following local improvement
loop. We give the details to ensure that none of the appeals to
minimality requires a global search.

\subhead{Regularity test}
Call a coloring \emph{regular} when the defects are a matching,
each has one missing color at each end with these colors different,
and the paths of Lemma~\ref{lem:rotation} exist and give disjoint
cycles with all spokes of the specified types. The following test
either extracts this structure or reduces the number of defects.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Fill any immediately colorable defect. Two incident defects
allow a decrease by the first path interchange of
Lemma~\ref{lem:rotation}. Otherwise trace the two-color path at each
defect. If it misses the other endpoint, swap on it and fill the defect.
\item On each resulting cycle check for a different defect incident
to a path vertex. Move the cycle's defect along the path up to this
vertex. This gives two incident defects, so apply step (1).
\item If two cycles intersect, slide to first contact with the second
as in Lemma~\ref{lem:rotation}. The second alternating path has kept
its colors and now has a foreign defect at the contact. Apply step (2).
\end{enumerate}
After checking for incident defects, process the paths one at a time,
performing steps (2) and (3) on each new path before tracing another.
The endpoints are never leaves once immediately
colorable defects are filled. Internal path vertices have both
alternating colors, so after step (2) their third edges all have the
right color. Regularity suffices for independent rotations. The
triangle argument now gives length at least five.

\subhead{Testing the local rules}
Whenever we make a type change, first check regularity of the result.
A failure gives a decrease, as above. Otherwise the description of
changed types and surviving positions in Section~\ref{sec:switches}
applies verbatim. In particular we can recognize the new cycle by the
prepared edge that is still a defect. No untouched defect has changed
type.

Test Lemma~\ref{lem:adj} by scanning consecutive pairs. Each violation
gives the simultaneous changes and filling in its proof. For a
violation of Lemma~\ref{lem:two}, make its first switch and retest
regularity and Lemma~\ref{lem:adj}. In the linked case these tests
must find a decrease, since otherwise the new center contradicts
the adjacency rule. In the marked case use the final interchange
and filling in that proof if the tests pass. For a violation of
Lemma~\ref{lem:transfer}, make the indicated center switch and test
regularity and both spacing rules. If none failed, the new link
would violate Lemma~\ref{lem:two}. These calls have bounded nesting
depth, and the tests on the intermediate states do not require any
ordering of the types.

A violation of Lemma~\ref{lem:rank} permits a promotion at a link
or mark, or the five-edge interchange in its proof. If the resulting
coloring is regular, the promoted types increase the rank sum.
For the five-edge operation the original higher defect retains its
two missing colors since neither endpoint was on the interchanged
path. Regularity makes the missing colors sufficient to read off
every new type.

\subhead{Termination and assembly}
Restart on a decrease or a successful promotion. Each successful
promotion increases the sum of type ranks, where $X,Y,Z$ have ranks
$2,1,0$, respectively. This sum is bounded for a fixed defect count.

Once the tests pass, apply the explicit choices of
Proposition~\ref{prop:selection}, using a bipartition for the arrow
assignment. For each dense pair seek separated edges. If necessary
look up a constant-size certificate by trying the stated symmetries.
An ordinary row may decrease the defect count directly. If a two-port
reduction is needed, use just one such pair and the current partial
coloring, before any local replacements. Removing the pair and
dropping one of the two equal boundary colors decreases the budget by
one. Add one colored leaf at the replacement vertex, recurse and lift by
Lemma~\ref{lem:twoport}. Otherwise all choices assemble as in
Theorem~\ref{thm:main}. Each recursive call has fewer original
vertices and there is at most one child per call.
At the end remove the padding.

\subhead{Bounding the number of restarts}
We count work along the entire chain of reductions. Write $S_f(x)$
for the set of ordinary colors at $x$. Use the score
\[
  s(f)=\sum_{uv\text{ a defect}}\enspace
       \sum_{a\in S_f(u)\cap S_f(v)}\operatorname{rank}(a).
\]
This agrees with the sum of type ranks on regular colorings and lies
between zero and $3k$ even on intermediate colorings with at most
$k$ defects. Thus a successful promotion increases it by at least one.

A step decreasing the number of defects can lower this score by only
$O(1)$. Indeed only a bounded number of defects are moved, filled or
created, and only a bounded number of vertices change their sets
$S_f(x)$. Each vertex occurs in at most three summands of the outer
sum, each worth at most three. For a two-color component interchange the internal vertices
keep both colors. In a rotation all positions except the ends of the
old and new defects keep their sets. For a slide to first contact the
middle of the traversed segment still alternates, with changes of sets
possible only at the ends of the old and new defects. The other
interchanges have bounded length. The nested tests before a decrease
use a bounded number of these operations. Count successive greedy
fillings individually.

Each projection also alters the score by at most a constant. A triangle
or a two-port row has bounded order, the one possible long interchange
in the triangle projection preserves internal color sets, and distant
leaf colors are retained. The number of projections is $O(n)$ and
there are at most $k=O(n)$ decreases. The total possible drop is
therefore $O(n)$, so the number of successful promotions is $O(n)$ too.

\subhead{Cost of a scan}
Use adjacency lists and arrays indexed by vertices and edges, with
constant time for operations on indices of $O(\log n)$ bits. A
regularity test takes $O(n)$ time. Stop at the first failure, so the
paths already accepted are disjoint and at most one further path need
be traced. Store the cycle, predecessor, successor and spoke of each
position. Each rule is tested by a linear scan with constantly many
possibilities per position. Only the first violation calls for a
change, with a bounded number of additional scans and path operations.

Selection takes linear time by traversing the cycles and the union of
the two matchings, marking used centers and forbidden edges in arrays.
Recognizing $P,T$ takes constant time once the order is known, since
we need only try bijections at orders 10 and 12.
For a dense pair with longer length at least 13, fix one edge on the
shorter cycle and scan the other. Each distance test inspects bounded
neighborhoods. All smaller pairs take constant time each. Projection
and lifting take at most linear time per call. Thus there are $O(n)$
scans, projections and lifts in total, each costing $O(n)$.
\end{proof}
\section{Prescribed colors at a boundary}\label{sec:boundary}

The proof allows us to keep the ordinary colors on a set of edges
whose removal leaves the resistance unchanged. First we give a local
version. Call a family of sets $M(v)\subseteq\{X,Y,Z\}$ of sizes
$3-\deg_G(v)$ \emph{feasible} if there is a minimum coloring of $G$
in which no color of $M(v)$ occurs at $v$. Equivalently, we can give
the new leaf edges at each $v$ the colors of $M(v)$, in some specified
order, in a minimum coloring of $G^+$. Minimality here is among all
partial colorings, with no constraints.

\begin{theorem}\label{thm:pins}
In Theorem~\ref{thm:main} we may require any feasible family $M(v)$
to remain absent at the specified vertices.
\end{theorem}
\begin{proof}
Take a smallest counterexample, with a minimum coloring of $G^+$
respecting the prescribed leaf colors. Maximize the sum of the type
ranks subject to these prescriptions. If there are no leaves the
conclusion is Theorem~\ref{thm:main}. The alternating-cycle,
adjacency, two-step and transfer lemmas apply without change. They
are consequences of unrestricted minimality. In particular, when
proving a spacing rule by contradiction we may temporarily change a
leaf color. None of these four arguments needs a lower bound of five
on cycle lengths.

\subhead{Triangles}
We cannot simply start with the projection in
Lemma~\ref{lem:triangle}, as a two-color interchange could reach
a prescribed leaf. Instead consider a triangular defect cycle
that has a link or a shared position. Its three spokes have the same
color $A$, hence three distinct outside ends. By Lemma~\ref{lem:adj}(b)
it has no mark, since all its positions are consecutive in pairs.
Change the spoke at a linked or shared position to a different color
$B$ by operation (b) or (c) of Section~\ref{sec:switches}.
This uses no leaf edge. Contract the triangle, keeping the $B$-edge
and one of the $A$-edges and clearing the other $A$-edge. This
removes one internal defect and adds one defect. It preserves all
prescribed colors.

The contracted graph is simple, connected and subcubic. Its resistance
cannot be smaller, since \emph{any} partial coloring lifts with no
additional defect by the opposite-edge rule of Lemma~\ref{lem:triangle}.
Thus our projection is minimum. The contracted graph still has
a deficient vertex, so it is neither exception. By minimality its
solution with the same prescribed colors lifts as before, a contradiction.

Every triangular defect cycle left is therefore isolated from all
other cycles in the interference test. It has at most one mark.
Choose the opposite edge if marked, and any edge otherwise, and
set these triangles aside.

\subhead{Selection}
On the remaining cycles both arguments of Lemma~\ref{lem:rank}
that use links or the five-edge path preserve all leaf colors.
Consequently every link still has type $X$, and consecutive downward
contacts still have a single lower partner. Marks can now occur
on the lower types as well.

Use the proof of Proposition~\ref{prop:selection}, adding every
lower mark to the blocked positions of its own cycle. Its two
neighbors are neutral by Lemma~\ref{lem:adj}(b). Hence the enlarged
blocked set is independent. No added mark can flank a forbidden edge,
because its endpoint would be shared. Nor can a mark lie in or
immediately next to a run used for alternatives. Thus the proof for
$Y$ and $Z$, including the argument with the set $J$, applies with
these added exclusions. The choices avoid every mark. Rotations and
the local $\mathrm O$ and $\mathrm S$ actions preserve the prescribed
leaf colors.

\subhead{Two ports}
For an unchorded $\mathrm R$ row use the projection of
Lemma~\ref{lem:twoport}. No vertex removed is marked, so all old
prescriptions remain. The smaller graph $H$ has resistance exactly
$\res(G)-1$. The projection gives one inequality. For the reverse,
apply Theorem~\ref{thm:main} on $H$ without prescriptions and lift
the result with one additional defect. Thus the projected coloring
is minimum. At the new vertex $b$ one incident edge is colored $X$
and the other is blank. Give its new leaf edge any other ordinary
color. This makes the augmented prescriptions feasible. By minimality
of the counterexample we can now use the prescribed result on $H$.
The lift removes the new leaf and keeps the original prescriptions,
giving the final contradiction.
\end{proof}

\begin{cor}\label{cor:prescribed}
Let $G$ satisfy Theorem~\ref{thm:main}, let $S\subseteq E(G)$ satisfy
$\res(G-S)=\res(G)$, and let $f$ be any minimum coloring of $G$.
There is an optimal packing that agrees with $f$ on $S$ and uses
only ordinary colors on all edges meeting $S$.
\end{cor}
\begin{proof}
For $S=\varnothing$ apply Theorem~\ref{thm:main}. Otherwise the
equality forces every edge of $S$ to be colored by $f$, and the
restriction to each component of $G-S$ to be minimum there. Each
component has a vertex of degree below three. Reserve at each vertex
the colors on the removed incidences there, extending to a full
set of absent colors of the required size. These sets are feasible.
Apply Theorem~\ref{thm:pins} to each component and restore $S$
with its original colors. No special edge touches an endpoint of an edge in $S$,
by the degree condition in the components. A path between special
endpoints that uses $S$ must therefore have length at least
$1+1+1=3$, even if it returns to the same component. The number
of special edges is the sum of the component resistances.
\end{proof}

\subhead{Constructive version}
Given a minimum coloring with its prescribed absences, the conversion
of Theorem~\ref{thm:pins} also takes $O(n^2)$ time. Use only the
interacting-triangle projection above, and test the regularity and
spacing rules as before. Their failure would decrease the unrestricted
number of defects, which is impossible. In the promotion test omit
promotions at leaf edges. Each remaining promotion increases the same
score as in Section~\ref{sec:algorithm}. The triangle projection uses
only a bounded number of rotations and local changes, so the score
estimate is unchanged. All projected colorings are minimum. In
Corollary~\ref{cor:prescribed} apply this procedure on the separate
components. Their squared orders sum to at most $n^2$. The input
promises of optimality and unchanged resistance are not tested by
this procedure.

\subsection{Two- and three-edge cuts}

Take a bipartition $U,V$ of the vertex set. Write $\res(U)$ and
$\res(V)$ for the resistances of the induced subgraphs, whether
connected or not. Number the $k$ edges crossing the cut. For a
shore $W$, replace each cut incidence there by a separate pendant
edge. Let $\mathcal B(W)$ be the set of words of length $k$ of
ordinary colors possible on these edges when the internal coloring
is minimum. The word lists colors in cut order. Each set is nonempty
since we can fill the pendant edges greedily. It is closed under
all permutations of the three colors. We allow cut edges to share
endpoints, in which case the corresponding colors must differ on
that side.

\begin{prop}\label{prop:smallcuts}
For a connected subcubic graph and $k\in\{2,3\}$,
\[
 \res(G)=\res(U)+\res(V)+
 \begin{cases}
 0 & \text{if }\mathcal B(U)\cap\mathcal B(V)\ne\varnothing,\\
 1 & \text{otherwise}.
 \end{cases}
\]
In the first case every common word is realized in an optimal
packing, with all edges incident to the cut edges ordinary.
In the second case a minimum partial coloring can leave exactly
one of the cut edges blank.
\end{prop}
\begin{proof}
Restriction gives the sum as a lower bound. Equality requires
every cut edge to be ordinary and the coloring on each shore to be
minimum, hence a common word. Conversely join any two minimum
colorings with a common word. Corollary~\ref{cor:prescribed} with
the cut as $S$ gives the packing assertion. Its proof for nonempty
$S$ needs no exceptions, since each resulting component has a
deficient vertex. These observations apply to cuts of any size.

For two edges the words on the two shores can always be made to
agree at one position by a permutation. For three edges both shores
admit nonconstant words. Indeed, if the three pendant edges all
have color $X$, interchange $X,Y$ on the two-color path from the
first leaf. The path contains one or two of the three pendant edges,
so the new word is nonconstant. The internal blanks are unchanged.

In a nonconstant word of length three at least two of the three
pairs of positions have different colors. Thus on the two shores
there is a pair with different colors in both words. Permute the
colors on one shore to agree on that pair. Leaving the remaining
cut edge blank gives the claimed upper bound.
\end{proof}

\subhead{Sharpness}
For two edges take $P$ minus one link of its pentagons, and $K_4$
minus an edge, joined at the two pairs of deficient vertices.
The first shore is \texttt{0-142}, since filling the dash with
$3$ gives the pentagon word of step $-2$. It has resistance
one by the certificate and the obstruction for $P$.
Equal incidence colors would extend to $P$ with just one defect.
The second shore is three-edge-colorable and requires equal colors
by parity.

For three edges join $P-v$ to $K_{3,3}-w$ by matching the three
deficient vertices of each shore. The first has resistance one
as proved in Section~\ref{sec:sharp}, and its word cannot have
three distinct colors, since we could restore $v$ with no new defect.
The second is three-edge-colorable. Each color misses an odd
number of its five vertices in an internal three-edge-coloring,
so the three missing incidences have distinct colors. Again the
extra unit is necessary. Both examples have order 14.

\subsection{Across bridges}
\begin{cor}\label{cor:bridges}
In a connected subcubic graph with bridges, the resistance is the sum
of the resistances of the components obtained by deleting all bridges.
An optimal packing can be chosen so that every bridge and every edge
sharing a vertex with a bridge has an ordinary color. The colors
on the bridges may be taken from any minimum coloring.
\end{cor}
\begin{proof}
Each component has a vertex of degree at most two and so is neither
exception. Apply Theorem~\ref{thm:main} in each. A vertex incident
with $k$ deleted bridges has at least $k$ available ordinary colors.
Root the tree of components. Assign different available colors to the
child bridges at each vertex, permuting the ordinary colors of a fresh
child component to match the parent bridge. Every special endpoint
within a component is at distance at least one from each bridge
endpoint in that component. Thus between components the endpoint
distance is at least $1+1+1=3$. Distances within a component cannot
be shortened by a bridge. Restricting any partial coloring back to
the components proves the reverse inequality for resistance. The
last assertion now follows from Corollary~\ref{cor:prescribed}.
\end{proof}
\section{A protected neighborhood}\label{sec:root}

The degree condition keeps special edges off deficient vertices. At
any one such vertex we can gain another step, even when the colors
are prescribed as in Section~\ref{sec:boundary}.

\begin{theorem}\label{thm:root}
Let $G$ be connected and subcubic, let $x$ have degree at most two,
and let $M$ be any feasible family. There is an optimal packing as
in Theorem~\ref{thm:main} in which the colors of $M(v)$ are absent
at every $v$ and every special endpoint is at distance at least two
from $x$.
\end{theorem}

There is always a feasible family. At each vertex choose the requisite
number of absent ordinary colors in any one minimum coloring.

\begin{cor}\label{cor:assigned}
Let $S$ be a nonempty edge set of a connected subcubic graph $G$
with $\res(G-S)=\res(G)$. In each component of $G-S$ we may name
one vertex of degree at most two in that component. For any minimum
coloring $f$ of $G$ there is an optimal packing as in
Theorem~\ref{thm:main} agreeing with $f$ on $S$, with all special
endpoints at distance at least two from every named vertex and at
least one from every endpoint of $S$. Distances are measured in $G$.
\end{cor}
\begin{proof}
Each component meets an edge of $S$. Name one of its ends there
if no vertex was specified. In the proof of
Corollary~\ref{cor:prescribed}, apply Theorem~\ref{thm:root} in
each component. The same argument proves separation after restoring
$S$. A path from a named vertex to a special endpoint using any edge
of $S$ has length at least two, counting that edge and at least one
step after its last use of $S$.
\end{proof}

A \emph{side} is a connected graph with one vertex of degree two,
its \emph{root}, and every other vertex of degree three. Cutting a
bridge in a cubic graph produces two sides. By the degree sum and
simplicity their orders are odd and at least five.

\begin{cor}\label{cor:specified}
Given a bridge $e$ in a connected subcubic graph and any minimum
coloring, there is a single optimal packing retaining all its bridge
colors in which all special endpoints have distance at least two
from both ends of $e$ and from at least one end of each other
bridge. No special edge touches any bridge. Special edges on opposite
sides of a bridge have line-graph distance at least five, or at least
six if the bridge is $e$.
\end{cor}
\begin{proof}
Delete every bridge. By Corollary~\ref{cor:bridges} this preserves
resistance. Root the tree of components at a component incident
with $e$, and name its endpoint of $e$. In every other component
name the endpoint of the bridge toward the root.
Apply Corollary~\ref{cor:assigned}. The endpoint distance across
a bridge is at least $1+1+2=4$, increasing to $2+1+2=5$ across $e$.
Now use \eqref{eq:distance}.
\end{proof}

Both the extra step and the one-vertex restriction in
Corollary~\ref{cor:assigned} are sharp. In $K_4$ with one edge
subdivided all vertices are within two steps of the root, and three
matchings cover at most six of the seven edges. Join two such sides
to obtain a cubic example. For the second claim, attach three such
sides by bridges at the ports of $P-v$. This nine-vertex subgraph
consists of a hexagon and three ports, each adjacent to a different
opposite pair. It needs a defect by parity, as shown in
Section~\ref{sec:sharp}. Avoiding all the bridge ends leaves only
the hexagon for that defect. Requiring an extra step from two of
the ports leaves just two opposite vertices of the hexagon. In
particular, the extra step at both ends of all bridges is impossible.

\subsection{Two additional switching rules}

\begin{lemma}\label{lem:rootblock}
Suppose $p$ is two steps from a mark $x$ on its defect cycle $C$
and meets a position $d$ of another cycle $D$ at a center $w$.
Then $d$ cannot be two steps from a mark or a link on $D$.
\end{lemma}
\begin{proof}
For this proof name the types of $C,D$ as $Z,X$ respectively.
Write $x,u,p$ in order on $C$. Switch at the mark $x$ twice,
first to $Y$ and then to $X$, each time preparing with defect
$xu$. The first switch makes $up$ a spoke at $u$, so the second
puts it back on the cycle. Now $p$ lies on the new $X$-cycle
through $x$. The edge $pw$ cannot be its spoke at $p$, since $wd$
is still an $X$-spoke of $D$. Thus $w$ is on the new cycle and
$wd$ is a link. All cycles other than the one through $x$ have
been kept. Any original link on $D$ went to one of those unchanged
cycles since the original type at $x$ was $Z$. The two conclusions
follow from Lemma~\ref{lem:two}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.9cm,y=.92cm]
\foreach \shift/\stage/\cap in {0/0/{Before the switches},8.25/1/{After the second switch}}{
 \begin{scope}[xshift=\shift cm]
 \draw[M] (0,0)--(1.45,0)--(3,0);
 \draw[M] (4.6,1.12)--(6.55,1.12);
 \draw[S] (4.6,1.12)--(4.6,0);
 \ifnum\stage=0
  \draw[M] (3,0)--(3,-1.12);
  \draw[S] (3,0)--(4.6,0);
  \draw[M] (4.6,0)--(5.9,-.75);
  \draw[S] (1.45,0)--(1.45,-1.12);
  \node[L,left] at (1.42,-.55) {$Z$};
  \node[L,left] at (3,-.55) {$X$};
 \else
  \draw[S] (3,0)--(3,-1.12);
  \draw[M] (3,0)--(4.6,0)--(5.9,-.75);
  \draw[S] (1.45,0)--(1.45,-1.12);
  \node[L,left] at (1.42,-.55) {$X$};
  \node[L,left] at (3,-.55) {$X$};
 \fi
 \draw[white,line width=2.2pt] (0,0)--(1.45,0);
 \draw[H] (0,0)--(1.45,0);
 \foreach \x/\y in {0/0,1.45/0,3/0,4.6/0,4.6/1.12}
   \node[v] at (\x,\y) {};
 \foreach \x/\name in {0/x,1.45/u,3/p}
   \node[L,above] at (\x,.03) {$\name$};
 \node[L,below] at (4.6,-.06) {$w$};
 \node[L,above] at (4.6,1.16) {$d$};
 \node[L,above] at (5.92,1.16) {$D$};
 \node[L,below] at (2.25,0) {$Y$};
 \node[L,above] at (3.8,0) {$Z$};
 \node[L,right] at (4.65,.57) {$X$};
 \node[L] at (3.3,-1.55) {\cap};
 \end{scope}
}
\draw[-{Stealth[length=2.2mm]},draw=grayblue,thick] (6.25,0)--(7.55,0);
\end{tikzpicture}
\caption{Switching twice at $x$ turns $wd$ into a link. Thick edges are spokes and the dashed edge is a defect.}
\label{fig:root}
\end{figure}

\begin{lemma}\label{lem:six}
Two adjacent positions of one defect cycle cannot meet two adjacent
positions of another at two centers.
\end{lemma}
\begin{proof}
Suppose $p,q$ on the first cycle meet $a,b$ on the second at $w,z$,
respectively. Let the types be $A,B$. Give $pq$ color $B$ with
the defect on the other cycle edge at $p$, and give $ab$ color $A$
with the defect on the other cycle edge at $a$. The six-cycle
$p,w,a,b,z,q$ alternates $A,B$. Swap on it. All sets of incident
colors are unchanged, so the two defects keep their types. The
first alternating path must now use $pw$, colored $B$, and the
second must use $aw$, colored $A$. This contradicts disjointness
at $w$.
\end{proof}

\subsection{Choosing the type at the root}

Suppose Theorem~\ref{thm:root} fails and take a smallest counterexample.
In $G^+$ prescribe all new leaf colors as in Theorem~\ref{thm:pins}.
Pick one added leaf edge $e_x$ at $x$ and name its color $Z$ by
a global relabeling. Take a minimum coloring $f$ satisfying all
prescriptions and maximizing the sum of the type ranks subject to
them. The two preceding lemmas apply by unrestricted minimality,
as do the spacing and transfer rules. In these arguments an
intermediate coloring need not satisfy any prescriptions.

If $x$ lies on a defect cycle, it is a mark of type $Z$. Otherwise
call the positions adjacent to $x$ \emph{restricted}. Each is joined
to $x$ by its spoke, so its type is $X$ or $Y$ and there is at most
one of each type. Among the maximizing colorings we may arrange that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $x$ is a mark, or
\item $x$ is off the cycles and every restricted position has two
neutral cycle neighbors.
\end{enumerate}

To see this, let $g$ be restricted on a cycle of type $A$, and
let $t$ be a cycle neighbor of $g$. Prepare the cycle with defect
$gt$ and $Z$ missing at $g$. We can exchange the colors of $gx$ and
$e_x$. If $t$ is linked or marked, we can also change its spoke to
the third color and fill $gt$ with $A$, contradicting minimality.
The same applies to a shared $t$ if any position meeting it at its
center has type other than $Z$. Thus a shared $t$ meets just one
other position $b$, of type $Z$.

In that case go back to $f$ and switch at this center. Prepare with
defect $tg$ and $Z$ missing at $t$, and prepare $b$ missing $A$.
Exchange the two spoke colors at the center. The two defect types
are interchanged, with no change to the sum of ranks or to any
prescribed leaf color. The new cycle of type $Z$ through $tg$ must
use the $A$-edge $gx$ (the old spoke at $g$). Thus $x$ is a mark
in another maximizing coloring, as required.

\subhead{Triangles with prescriptions}
Any triangular defect cycle with a link or a shared position can
be contracted exactly as in Theorem~\ref{thm:pins}. It does not
contain $x$, since it has no mark. The smaller prescribed instance
retains $x$ and lifts with distances from $x$ nondecreasing.

A triangle $xyz$ carrying the mark $x$ needs a different projection.
The three external edges all have color $Z$ and therefore distinct
outside ends. Only $x$ can be marked. Switch three times at $x$,
each time preparing with defect $xy$, making the new types
$X,Y,Z$ in that order. The first switch puts the original spoke
at $y$ on the new cycle, so $yz$ becomes the spoke there. The
second switch puts $yz$ back on the cycle and the original spoke
at $y$ now has color $Y$. The third switch leaves that color
unchanged and restores $e_x$ to $Z$. No other prescribed leaf
can change in these rotations and switches.

Contract the triangle, keeping the attachments of $x,y$ and
clearing that of $z$. This removes the defect $xy$, costs at most
one defect and retains all prescribed colors. As in
Theorem~\ref{thm:pins} the projection is minimum. The contraction
vertex carries the prescribed leaf $e_x$, so it has degree at most
two before padding. Apply Theorem~\ref{thm:pins} to the smaller
graph. All the attachments are ordinary. On lifting, no special
endpoint is on the triangle, which contains the entire closed
neighborhood of $x$ in $G$.

The remaining triangular defect cycles are isolated in the interference
test. Each contains at most one mark and at most one restricted
position. These cannot occur together since a restricted position
has neutral neighbors. Choose an opposite edge if necessary, and
set these triangles aside. On the remaining cycles the rank argument
of Theorem~\ref{thm:pins} applies. All links have type $X$, and
marks on lower cycles are blocked as in that proof.

\subsection{When the root is a mark}

Let $C$ be the cycle through $x$, of type $Z$, indexed from $x$ in
cyclic order. It has no link. Keep any other marks blocked. Apply the choices in
Proposition~\ref{prop:selection} up to the choice of the $Z$-edges.
On $C$ use only the path of positions $2,\ldots,|C|-2$. Both its ends
are unmarked by Lemma~\ref{lem:two}. Neither can be blocked by
a fixed use, by Lemma~\ref{lem:rootblock}, since every fixed use
has a witness two steps away. The path has even order and at least
two vertices. If all unblocked runs had length one, independence
of the blocks would force alternation, impossible with both ends
unblocked. A run of length at least three contains an unforbidden
edge. A maximal run of length two cannot fail if both flanks are
blocked, by the proof of Proposition~\ref{prop:selection}.

If the whole path has two vertices, the only edge cannot be forbidden.
Indeed only these two positions of $C$ can be shared, so a requesting
run on a higher cycle would have length exactly two. This would
violate Lemma~\ref{lem:six}.

The remaining difficulty is a forbidden run of length two at an end
of the path. Reverse the orientation if necessary, so its positions
are $2,3$ and position $4$ is blocked. This cannot be a mark,
since position $3$ is shared. So the block comes from a fixed
choice on $A$.
Let $R$ be the cycle that requested the prohibition. Its type must
be $X$ by Lemma~\ref{lem:adj}(c) at $3,4$. The cycles $A,R$ are
distinct. By transfer at $3,4$ the witness of $A$ is a link to $R$.
Since $R$ made a request, it has no mark and this is its only link.

As $A$ used a link as witness, it is active and has no mark.
The first two positions on the other side of that same link are
both unlinked. Indeed a link there would have to go to $R$ by
the spacing rules, but $R$ has no second link. Reverse the
choice on $A$ to use those two positions. This keeps the arrow
and creates no mutual pair, since $R$ is not active. The new
choice on $A$ cannot block position $4$. Only its second position
can use a center, and this position differs from the old second
position since the cycle has length at least five. Position $4$
meets just $A$ at that original position by Lemma~\ref{lem:adj}(c).
Position $3$ meets just $R$ and hence remains unblocked.
The edge $3,4$ cannot be forbidden since the forbidden edges form
a matching and $2,3$ is forbidden. We can now take $3,4$ and
complete the other lower choices as before. This completes the
marked case, apart from pairs of dense partners.

\subsection{When the root is outside the cycles}

A restricted position is unlinked and has neutral neighbors. Thus
a dense cycle has none. Avoid a restricted position on a $Y$-cycle
by adding it to the blocked set. It has no shared neighbor, so it
cannot flank a forbidden edge or lie next to a position of $J$.
It cannot occur in a run giving alternatives, or immediately next
to such a run. If it is itself shared, the corresponding restricted position on
an $X$-cycle has neutral neighbors, so that position cannot occur
in a requesting run either. The lower-cycle argument is unchanged.

There is at most one restricted position on all $X$-cycles together.
If there is one, call it $g$ and its cycle $D$. For a marked $D$
choose the direction from a mark that avoids $g$. The two pairs
are disjoint since $|D|\geq5$. If $D$ is unmarked with at most
one link, the alternatives already avoid $g$, since its neighbors
are neutral. In the absence of a run, include $g$ in the independent
set to be avoided in case (2) of Proposition~\ref{prop:selection}.
A replacement for mutual arrows never uses $g$, since it touches
a link.

For an active $D$, try to use the usual choice after a link to
any specified partner, allowing either direction. With several
partners take a maximal run of links to that partner in the cyclic
list of links. The two gaps just outside this run each have at least
two unlinked positions. At most one contains $g$. With just one
partner, any gap of length at least two will do if it avoids $g$.
A gap of length two cannot contain $g$ and in one of length at
least four we can use the two positions at either end.

Hence the sole outstanding case has the following form.
All links of $D$ go to one cycle $E$. There are at least two such
links. One gap has three unlinked positions with $g$ in the middle,
and all other gaps have at most one unlinked position each. Every
position except $g$ is linked or adjacent to a link. In particular,
a choice avoiding $g$ on $D$ never uses a center.

\subhead{Postponing $D$}
Leave $D$ out of the arrow assignment. If $E$ is sparse, it is
marked or active. A replacement edge on $E$ can interfere only
with the cycle in its mutual pair, which is not $D$. Otherwise
the choice on $E$ avoids linked positions and excludes at most
two link mates on $D$. For $|D|\geq7$ there is an edge left even
after we exclude $g$. For $|D|=5$, the two links of $D$ have
nonadjacent mates on $E$. When $|E|\geq7$ we can avoid having both
mates as outer neighbors of the edge chosen on $E$. Indeed, a marked
choice has a mark as one outer neighbor. An arrow to a different
partner uses one outer neighbor linked to that partner. For an
arrow to $D$ choose a gap toward a different partner if one exists.
If $E$ has just the two links, choose the longer gap, of length at
least three. We have now excluded at most one mate besides $g$,
which suffices.

If $E$ is dense, it has no other partner and no center. Take on
$D$ the first and second positions after $g$. The first is
unlinked and its other neighbor is $g$, so this excludes at most
six edges of $E$. This suffices for $|E|\geq7$.

\subsection{The remaining pentagon}

We need only consider $|E|=5$. Number $D$ from $g=0$ with
$n=|D|$. Write the word of links to $E$ as in Section~\ref{sec:dense}.
Positions $0,1,n-1$ are unlinked and $2,n-2$ are linked. Unless
there is a separated choice, $3,n-3$ must also be linked. Otherwise
$1,2$ or $n-2,n-1$ would rule out at most four of the five edges.
The number of links is at most five, and consecutive linked positions
have images two steps apart in the pentagon. A consecutive run of
links therefore follows a constant step of $2$ or $-2$ by injectivity.

Up to reversing $D$ and the symmetries of $E$ the possibilities are
\[
 \texttt{--02-},\qquad \texttt{--0241-},\qquad
 \texttt{--02-314-},\qquad \texttt{--02-413-}.
\]
Indeed at $n=5,7$ there is just one run. At $n=9$ exactly one of
positions $4,5$ is unlinked. Take it to be $4$ by reflection, and
normalize the first run to $0,2$. The remaining three images
must then be $3,1,4$ or $4,1,3$. For $n\geq11$ positions $4$
through $n-4$ would require at least two further links in addition
to the four at the ends.

In the last two words Table~\ref{tab:gaps} gives ordinary colorings
keeping all port colors $X$, including any chords. These contradict
minimality. For the first word the pentagon $E$ has three ports
$6,8,9$. If there is a chord on $E$, it can only be $6,8$ or $6,9$,
and again we have ordinary colorings. We are left with the first
two words without a chord on $E$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lcccl@{}}
\toprule
Word & Chord & Switched ports & At $0$ & Colors \\
\midrule
\texttt{--02-} & 6,8 & -- & 0 & \texttt{1201201012122} \\
\texttt{--02-} & 6,9 & -- & 0 & \texttt{1201220120121} \\
\texttt{--02-} & -- & 6 & 0 & \texttt{231210212120} \\
\texttt{--02-} & -- & 6,1 & 0 & \texttt{201210212120} \\
\texttt{--02-} & -- & 6,4 & 0 & \texttt{121022012102} \\
\texttt{--02-} & -- & 6,8 & 0 & \texttt{210210202121} \\
\texttt{--02-} & -- & 6,9 & 0 & \texttt{120122012012} \\
\texttt{--0241-} & -- & 10 & 0 & \texttt{1232012012021012} \\
\texttt{--0241-} & -- & 10,1 & 1 & \texttt{0232012012021012} \\
\texttt{--0241-} & -- & 10,6 & 1 & \texttt{2123020202010121} \\
\texttt{--02-314-} & -- & -- & 0 & \texttt{1202102120201211210} \\
\texttt{--02-413-} & -- & -- & 0 & \texttt{1201202122012012110} \\
\bottomrule
\end{tabular}
\caption{Local improvements when position $0$ must be avoided. Read
the cycles, links and any indicated chord as in Table~\ref{tab:dense}.
Switched ports receive $1$. The column at $0$ specifies its spoke
color. All other unlisted spokes keep $0$.}
\label{tab:gaps}
\end{table}

Use digits $0,1,2$ for $X$, the color of $e_x$, and the third
color respectively. Remove the pair temporarily, leaving a separate
leaf at the inner end of each exiting edge. These edges have color
$0$. Interchange $0,1$ along the path starting at the leaf for port
$6$ in the first word or port $10$ in the second. This changes the
specified port and at most one further port. It cannot reach the
port at $g$, since its leaf, $x$, and the leaf of $e_x$ form a
separate $0,1$ component. We can independently exchange the colors
of the two edges in that component.

The table lists all possibilities, including a path reaching no
second port. The two ends of a possible chord on $D$ are both
treated as unchanged ports of color $0$, and the chord keeps that
color. The incidence test gives a proper partial coloring with at
most one defect in place of the two inside the pair. No exterior
edge changes defect status. This contradicts minimality and finishes
the exceptional gap case.

\begin{proof}[Completion of Theorem~\ref{thm:root}]
The gap argument may change prescribed leaf colors only in a
contradiction to unrestricted minimality. All actual choices avoid
every mark and every neighbor of $x$. For a pair of dense partners
both cycles avoid $x$ and its neighbors. Use the same local steps
as in Section~\ref{sec:dense}. In an $\mathrm R$ reduction, $x$
survives with its prescribed leaf. The projected coloring is minimum
and the new leaf color can be prescribed as in Theorem~\ref{thm:pins}.
Apply induction with this same root and use Lemma~\ref{lem:twoport}.
Distances from $x$ to surviving special endpoints cannot decrease.
The inserted special edge has endpoint distance at least two from
both ports. The lift retains all the original prescribed colors.
\end{proof}

\subsection{Algorithms with a protected neighborhood}

\begin{cor}\label{cor:rootalg}
The conversion of Theorem~\ref{thm:algorithm} can enforce the
additional separation at any one specified vertex of degree at most
two, still in $O(n^2)$ time. With an arbitrary proper partial
coloring as input the output has at most the input number of defects.
With a minimum input it can also retain any family of absent colors
as in Theorem~\ref{thm:root} realized by that input.
\end{cor}
\begin{proof}
For a minimum input, implement the proof just given. Relabel colors
only once at the beginning, undoing this at the end. Compared with
the algorithm for Theorem~\ref{thm:pins}, the three switches in
the triangle projection affect only a bounded number of incident
color sets. There is one new move preserving the rank sum, the
center switch that puts $x$ on a cycle. It can occur at most once
between promotions or reductions. Thus the same score argument
bounds the number of scans.

For an arbitrary input a decrease in the number of defects might
change $e_x$. To avoid repeated global relabelings, use a modified
score. The isolated vertex is immediate. For a pendant root remove
the pendant edge, solve by Theorem~\ref{thm:algorithm} and restore
it in an available color. Its other end was deficient after deletion.
For a degree-two root use the general triangle contractions of
Section~\ref{sec:algorithm}. If one contains $x$, continue by the
unrooted algorithm. The attachment edges will be ordinary, so
the whole neighborhood is protected after lifting.

On the remaining instances subtract $\operatorname{rank}(f(e_x))$
from the score $s(f)$ of Section~\ref{sec:algorithm}. Test regularity
and spacing as before. Use all promotions except at the mark $x$.
A violation of Lemma~\ref{lem:six} gives an interchange followed by
a failed regularity test since the two new cycles would meet. For
a violation of Lemma~\ref{lem:rootblock}, check regularity after each
of the two switches, then check spacing. Success of all these tests
would give the forbidden link two steps from a mark or an incompatible
link. Each failure yields an actual decrease.

Write $B=f(e_x)$. If $x$ is off the cycles, a restricted position
of type $A$ with $B$ ranking higher gives a promotion. Exchange
the colors of its spoke and $e_x$ after preparation. This changes
the defect type to $B$ and improves the modified score by twice the
difference of ranks, unless regularity fails. Hence at stabilization
every restricted position has type $X$ or $Y$. Use the same filling
and center-switch arguments as above, with $B$ in the role of $Z$.
The center switch preserves the modified score and makes $x$ a
mark. At a marked root we may switch the type to $Z$ if needed,
as this changes the two terms by equal amounts. Again test regularity
and restart after each change. There are at most two restarts with
unchanged defect count and score between strict changes. The first
can put $x$ on a cycle, and the switch to $Z$ keeps it there.
Table~\ref{tab:gaps} gives a strict decrease where needed with at
most one long interchange.

Each scan is linear. To test gaps, scan the cyclic list of links
in each direction, using only the first two positions after each
link and, if necessary, the next outer neighbor. In the marked case
one reversal at a blocked flank suffices, after which we can
recompute the lower choices. Against a dense partner of length at
least seven we fix the edge $1,2$ of $D$ before scanning that partner.
A pentagonal partner bounds the size of both cycles. The leaf
term in the modified score is bounded by two. Each additional move
affects only constantly many incident color sets. The argument
in Theorem~\ref{thm:algorithm} therefore still gives $O(n)$ scans.
\end{proof}

\begin{cor}\label{cor:bridgealg}
The conversions in Corollaries~\ref{cor:assigned}
and~\ref{cor:specified} take $O(n^2)$ time given the stated inputs.
For a set of bridges the separation also works from an arbitrary
proper partial coloring if we may change the bridge colors. The
output then has at most as many special edges as there were input
defects outside the cut set.
\end{cor}
\begin{proof}
Identify the bridges, if needed, by testing connectivity after each
single-edge deletion. Form the components of the specified deletion,
restrict the input to each component, and apply
Corollary~\ref{cor:rootalg} separately with the chosen roots. Their
orders $n_i$ satisfy $\sum_i n_i^2\le n^2$. For the minimum input
use the prescribed colors as above. For an arbitrary input and a
set of bridges, assign the missing colors and permute them along
the component tree as in Corollary~\ref{cor:bridges}. The assembly
takes linear additional time and adds no defects.
\end{proof}
\section{Sharpness on arbitrarily large graphs}\label{sec:sharp}

Question~3.8 of Gastineau and Togni~\cite{GT} asks when there are
arbitrarily large cubic graphs with no $(1,1,1,k)$-packing
edge-coloring, for $k\geq3$. By Theorem~\ref{thm:main} there are
none of order greater than twelve for $k=3$. For every $k\geq4$
there are arbitrarily large bridgeless examples. We quantify how
often the bound of four in Theorem~\ref{thm:main} must be tight.

Use the Petersen inflation of~\cite[Definition~2.1]{HO}. For a
connected simple cubic graph $H$ of order $t$, replace each vertex
by a copy of $B=P-v$, attaching the three incident edges bijectively
to the three degree-two vertices, or \emph{ports}, of $B$. Call
the result $I(H)$. The original edges of $H$ are now called
\emph{external}. The graph $I(H)$ is connected, simple and cubic of
order $9t$. It is bridgeless if $H$ is, since every internal edge
is on a cycle of $B$ and every cycle of $H$ lifts to a cycle.

\begin{theorem}\label{thm:sharp}
Every \pk-packing edge-coloring of $I(H)$ has exactly $t$ special
edges, one inside each block. Among such colorings the minimum
number of unordered pairs of special edges at line-graph distance
exactly four is $t/2$. Moreover $\res(I(H))=t$.
\end{theorem}

\begin{proof}
Draw $B$ as a hexagon $0,1,\ldots,5$ with three additional vertices
$a_i$, $0\leq i<3$, each joined to $i$ and $i+3$. To check the
description, add a common neighbor of the ports. In the two-pentagon
model of $P$, numbering the second pentagon from 5 through 9,
the hexagon becomes $(0,1,2,3,6,5)$, the ports become $(4,7,9)$
and the new vertex is 8.

There is no proper three-edge-coloring of $B$. Each color would
miss an odd number of its nine vertices, and the total number of
misses is three, one at each port. Thus the missing colors are
distinct, giving a three-edge-coloring of $P$ on adding back $v$.
Every partial coloring of $I(H)$ therefore has a defect inside
each block.

In a packing there is at most one special edge per block. Every
internal edge has a hexagon endpoint, and any two hexagon vertices
are within distance two, using the common port for opposite vertices.
For a port $a$, let $d(a)$ be its distance \emph{inside the block}
to the nearer endpoint of the special edge. Up to order, the three
values in each block are
\[
 (1,1,2)\quad\text{for a hexagon edge},\qquad
 (0,2,2)\quad\text{for an edge incident with a port}.
\]
In particular every external edge lies at line-graph distance at
most three from a special edge and hence has an ordinary color.

For an external edge $ab$ the two corresponding special edges are
at line-graph distance at most $d(a)+d(b)+2$. Consequently
$d(a)+d(b)\geq2$, with equality forcing distance four. Summing
over all $3t/2$ external edges gives
\[
 \sum_{ab\ \mathrm{external}}\bigl(3-d(a)-d(b)\bigr)
       =\frac{9t}{2}-4t=\frac t2 .
\]
Every positive term equals one. The pairs it counts are distinct
because $H$ is simple. This proves the lower bound.

For equality, use $X$ on every external edge and the following
pattern in each block, with hexagon subscripts read modulo six.
\[
\begin{array}{c|cccccc}
i&0&1&2&3&4&5\\ \hline
i(i+1)&X&Y&X&Z&X&\star\\
i\,a_{i\bmod 3}&Z&Z&Z&Y&Y&Y
\end{array}
\]
The three ordinary classes are matchings. Every special endpoint
is on the hexagon, so crossing to another block costs at least
three steps between endpoints. This gives a packing and attains the
resistance lower bound. The port at distance two can be chosen
arbitrarily by rotating the pattern.

Choose a cycle in $H$ and direct it cyclically. Let each vertex
of this cycle choose its outgoing edge. Let each remaining vertex
choose an edge toward the cycle along a shortest path. No edge
is chosen twice. In each block put the port at distance two on
the chosen edge. Exactly $3t/2-t=t/2$ external edges have both
ports at distance one. Only these give pairs at line-graph
distance four. Indeed a path between special endpoints using
two or more external edges has length at least four, and a path
using one has length at least $d(a)+1+d(b)$. This proves equality.
\end{proof}

Taking $H$ to be a prism $C_m\square K_2$, $m\geq3$, gives the
claimed bridgeless examples on $18m$ vertices. One pair at distance
four already rules out every $k\geq4$.
\section{The cost of an arbitrary cut}\label{sec:anycut}

The two-word argument has a general form. In fact one may start
with any partial coloring on each shore, for example the restriction
of a known coloring or a prescribed set of deletions.

\begin{theorem}\label{thm:half}
Let $G$ be subcubic and let $U,V$ be the shores of any cut
of size $k$. Given proper partial three-edge-colorings of the
two induced subgraphs, there is a proper partial three-edge-coloring
of $G$ with exactly the given defects within each shore and at
most $\lfloor k/2\rfloor$ defects in the cut. In particular
\[
  0\le \res(G)-\res(U)-\res(V)\le \lfloor k/2\rfloor .
\]
For connected $G$ other than $P,T$ the same upper bound on the
total number of defects is achievable in a \pk-packing.
\end{theorem}

\begin{proof}
Insert the separate pendant edges as above. Fill them greedily
on each shore. Allow changes within each shore that preserve
the exact set of internal defects, always coloring all the
pendant edges. Among such pairs of colorings choose one in
which the two words agree at as many positions as possible.
Write $m$ for the number of agreements and $d=k-m$ for the number
of disagreements.

For each disagreement $i$, say with colors $A,B$, look on
each shore at the two-color path starting at the pendant edge at
$i$. Swapping the colors along that path would repair $i$. It
changes at most one further letter on that shore, which must be
an agreement $j$ by maximality. Charge $j$ once from this shore
for $i$. Thus $2d$ charges are made.

An agreement $j$ can receive at most two charges from one shore.
Indeed its color and either one of the other two colors specify
a unique path from its pendant edge. This leaves at most one
possible starting position for each of the two color pairs.
If $j$ receives charges from both shores, their starting positions
must coincide. Otherwise perform the two interchanges, one on
each shore. They repair two different disagreements and can
lose only the one agreement at $j$. Consequently the total
number of charges at $j$ is at most two in all cases. It follows
that $2d\le2m$, so $d\le\lfloor k/2\rfloor$.

Join the agreements and leave the disagreements blank.
Take minimum colorings on the shores for the resistance bound.
Restriction gives the reverse bound. For a packing we can use
Theorem~\ref{thm:main} or the conversion algorithm. This last
step may move the defects.
\end{proof}

The proof gives an algorithm. From the first disagreement for
which a path does not reach an agreement, perform the interchange.
If every path reaches an agreement and $d>m$, use two paths
charging one agreement from different starting positions and
opposite shores. Each improvement raises $m$. For a scan, label
the components of each two-color graph, recording the port
ends in each component. This takes linear time. Hence for $n$
vertices the construction takes $O(n(k+1))$ time before any
conversion to a packing.

\begin{theorem}\label{thm:halfsharp}
For every $k\ge4$ there is a simple cubic graph of edge
connectivity three and girth at least five with a cut of size $k$
that is a matching, such that both shores are connected and
three-edge-colorable and the minimum fourth class has size
$\lfloor k/2\rfloor$.
\end{theorem}
\begin{proof}
Let $m=\lfloor k/2\rfloor$. Take a tree with $m$ leaves and all
its other vertices of degree three. Join the leaves in a cyclic
order, using two parallel edges around the pair for $m=2$.
This auxiliary cubic multigraph has no cut of size less than
three. A cut separating leaves uses a tree edge and at least two
cycle edges. A nonempty set of internal vertices of the tree
has at least three edges leaving it by summing degrees in a forest.

At each leaf substitute a copy of $B=P-v$, joining the tree edge
at $x=a_0$ and the two cycle edges at $a_1,a_2$ in the hexagon
notation of Section~\ref{sec:sharp}. For now put the internal
vertices of the tree and all $x$ on the first shore and all
remaining vertices on the second. There are two crossing edges
per copy. For odd $k$, move hexagon vertex $0$ to the first shore
in one copy. This replaces one crossing edge by two.

In each copy one vertex on the first shore still has two crossing
edges, namely $x$ or, in the modified copy, vertex $0$. Replace
that vertex by the Heawood graph minus a vertex, giving its three
incident edges separate ends. For clarity, the Heawood graph has
vertices $L_i,R_i$, $i\in\mathbb Z/7$, with $L_i$ joined to
$R_{i+s}$ for $s=0,1,3$. Remove $L_0$. The three values of $s$
give a three-edge-coloring. The graph has girth at least six,
since the six nonzero ordered differences of $0,1,3$ are distinct.
It has edge connectivity three. Indeed for any two of the three
values of $s$ their edges form a Hamilton cycle, since a nonzero
step generates $\mathbb Z/7$. The three resulting cycles each
cross every nontrivial cut at least twice, counting each edge
twice in all.

For both substitutions we used a cubic graph of edge connectivity
three with one vertex removed. Such a substitution preserves
edge connectivity three. In a cut of size at most two, if the
vertices exterior to the inserted part all lie on one side, put
the removed vertex on that side to get the same cut size in the
inserted graph before removal. If the inserted part lies wholly
on one side, contract it. Otherwise both parts split. Each then
has at least two internal cut edges, since at least one of its
two shores meets at most one of the three attaching edges and
has cut size at least three before substitution. This also proves
the assertion when the initial multigraph has parallel edges.
The result is simple, as all cycle edges of the initial graph
now have separate ends. Any cycle passing through one of the
inserted parts uses a path between distinct ports. In $P-v$
such a path has length at least three and in the Heawood graph
minus a vertex at least four. Two more edges are needed to leave
and return. Since the unexpanded tree has no cycle, the resulting
graph has girth at least five.

The cut is now a matching. The first shore is a tree with
substituted parts. Color the tree greedily and permute colors in
each inserted part to match its one attachment on that shore.
For the second shore, $B-x$ is connected and has a coloring with
both remaining ports missing the same color. In order on the six
hexagon edges starting at $0$, use \texttt{010202}. On the edges
to ports at positions $1,2,4,5$ use \texttt{2211}. Thus all joins
around the ring can use $0$. In the modified copy just restrict
this coloring after removing vertex $0$, which leaves that
shore connected.

Finally each of the $m$ disjoint expanded copies of $B$ needs an
internal defect. An ordinary coloring there would contract the
Heawood part to yield an ordinary coloring of $B$. Indeed fill
any absent attachment temporarily at its inside end. The three
attachment colors are distinct by parity on the 13 vertices,
as each color must occur an odd number of times on the boundary.
This proves the lower bound. Theorem~\ref{thm:half} gives the
matching upper bound.
\end{proof}
\section{How many special edges are needed?}\label{sec:beta}

For a connected graph write $\beta(G)=|E(G)|-|V(G)|+1$ for its
cycle rank. Call the components left after removing all bridges
the \emph{pieces} of $G$. They may include single vertices.
Let $D$ denote $K_4$ with one edge subdivided, and let $\mathcal H$
consist of the connected graphs with six vertices of degree three
and one of degree two, with no other vertices.

\begin{theorem}\label{thm:beta}
Every connected subcubic graph satisfies
\[
                 3\res(G)\le \beta(G).
\]
Equality holds exactly when every piece is a single vertex, $D$ or $P$.
The difference $\beta(G)-3\res(G)$ is one exactly when one piece is
a cycle, a member of $\mathcal H$, $P-v$ or $T$, and all other pieces
are of the equality types.
\end{theorem}

For example, a connected cubic graph of order $n$ has
$\res(G)\le\lfloor(n+2)/6\rfloor$. If it is bridgeless and distinct
from $P$, then $\res(G)\le n/6$, with equality just for $T$.
Equivalently at least $8/9$ of its edges admit a proper
three-edge-coloring. For comparison, the odd-girth bound of
Fouquet and Vanherpe~\cite{OddGirth} gives $15/17$ at odd girth
five and is stronger at larger odd girth. Our bound also treats
triangles. Theorem~\ref{thm:main} realizes these deletion bounds
with the distance condition except at $P,T$. For larger bridgeless
cubic graphs there are stronger numerical bounds, notably that of
Steffen~\cite{Steffen}. Section~\ref{sec:fourrank} improves our
bound for graphs with bridges.

\subsection{The triangle-free case}

We first prove the following statement for a connected bridgeless
triangle-free graph $G$ of minimum degree at least two and maximum degree at
most three. Write $t$ for its number of vertices of degree three.
Then
\begin{equation}\label{eq:tbound}
  6\res(G)\le t\quad\text{unless }G=P.
\end{equation}
We also classify equality in this inequality as part of the induction
on the order of a piece in Theorem~\ref{thm:beta}. In doing so we
may assume that $6\res\le t+2$ holds for every smaller nontrivial
piece, allowing triangles.

Choose a minimum coloring of $G^+$ with the greatest total number
of marks on its defect cycles, in place of the rank maximization.
Lemmas~\ref{lem:rotation}, \ref{lem:adj} and~\ref{lem:two} still apply.
All defect cycles have length at least five.

\begin{lemma}\label{lem:spare}
Suppose a position $p$ has a spoke to a vertex $w$ of degree two in
$G$ outside all the defect cycles.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Neither cycle neighbor of $p$ is linked or marked.
\item If the cycle has no mark, no cycle neighbor of $p$ has a spoke
to another such vertex.
\item If the cycle has just one mark, it is not two steps from $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $A$ for the type, $B$ for the color of the other old edge
at $w$, and $C$ for the color of its leaf edge. We may change
$pw$ to $C$ by interchanging it with the leaf edge, preparing at $p$
as in Section~\ref{sec:switches}. For (a), a linked or marked
neighbor $q$ could change its spoke to $B$ at the same time, allowing
us to fill $pq$ with $A$. For (b), change just at $p$ with defect
$pq$. The old spoke at $q$ enters the new cycle. If its end had
degree two in $G$, we would gain a mark, losing none elsewhere.

For (c), let $x,q,p$ be consecutive with $x$ the sole mark.
Change the leaf color at $x$ to $B$ with defect $xq$. Now $qp$
is a spoke of color $B$. The new cycle misses $w$, since its leaf
edge still has color $C$. It also misses $p$, since otherwise $pw$
of color $A$ would be a cycle edge. Prepare again with defect $xq$
and change the leaf color at $x$ to $C$. The spoke $qp$ enters the
cycle, and so must $pw$, still of color $A$. We have gained the mark
$w$ while retaining $x$, a contradiction.
\end{proof}

\subhead{Counting vertices of degree three}
Credit each such vertex on a defect cycle to that cycle. Each such
vertex off the cycles having a cycle neighbor divides one unit equally
among the cycles it meets. The total is at most $t$. Each share is
at least $1/3$. No two spokes of the same cycle meet off it. In
particular, a neutral position whose spoke is neither a chord nor
an edge to a degree-two vertex contributes a full additional unit.

\emph{Pentagons.}
There are no chords. A pentagon with a mark has just one mark and
no links by the spacing rules. All four remaining spokes lead to
vertices of degree three by Lemma~\ref{lem:spare}. The two neighbors
of the mark are neutral, giving a total strictly greater than six.
With no mark and no link, at least three spokes lead to vertices
of degree three by Lemma~\ref{lem:spare}(b). Equality at six
would require three centers meeting three cycles each. Two would
be at consecutive positions, forbidden by Lemma~\ref{lem:adj}(c).
With some but not all positions linked, every unlinked position
next to a link supplies a full additional unit by
Lemmas~\ref{lem:adj} and~\ref{lem:spare}(a). There are at least two
such positions unless exactly one is unlinked. Thus only the case
of four links can give exactly six here.

All links of a pentagon go to the same cycle by
Lemmas~\ref{lem:adj} and~\ref{lem:two}. A fully linked pentagon has
only five units. If its partner is another pentagon the entire graph
is $P$, since consecutive images must take steps of size two, with
consistent sign by injectivity. Otherwise transfer one unit to the
pentagon from its longer partner.

\emph{Cycles paying for pentagons.}
A cycle of length at least seven paying $k>0$ units has at least
$5k$ linked positions. If it has a mark, the four positions within
two steps of that mark are neither marked nor linked. Hence it
retains at least $4k+4>6$ units. If unmarked it retains at least
$\max(7,5k)-k$, exceeding six except possibly for length seven
with $k=1$. In that case the two remaining positions cannot be
linked by the spacing rules and saturation of the pentagon.
Each is next to a link, so equality requires a chord joining them.
Their cyclic distance is three by triangle-freeness. Number them
$3,6$ on the heptagon. By Lemma~\ref{lem:adj}(a) we can number the
pentagon so the mates of $0,1,2$ there are $0,3,1$, respectively.
The remaining mates are $2,4$ in either order. These are the words
\texttt{02415} and \texttt{02514} of Table~\ref{tab:dense}. Each
admits an ordinary coloring, including the chord colored $0$,
contradicting minimality.

\emph{Other cycles.}
A cycle making no transfer of length $\ell\ge9$ has at least
$\lceil 2\ell/3\rceil\ge6$ unmarked positions by mark spacing.
A heptagon has at most two marks. With two, the four neighbors of
the marks are distinct and neutral. At least two of these four
spokes leave the heptagon. Indeed there are five non-leaf spokes
counting both ends of a chord, so the number leaving in $G$ is odd,
and it cannot be one by bridgelessness. These two give full units
by Lemma~\ref{lem:spare}(a), for a total of at least seven. With
at most one mark there are already six vertices of degree three.

This proves \eqref{eq:tbound}. Suppose now there is equality, so
every cycle retains exactly six units. If there is no defect, $t=0$
and $G$ is a cycle. Otherwise consider any defect cycle.

\emph{Length at least nine.}
It must be a nine-cycle with three equally spaced marks. All six
other positions are next to marks and hence must be chord ends by
Lemma~\ref{lem:spare}(a) and equality. The graph consists of this
cycle and its chords. Adding a vertex adjacent to all three marks
gives a bridgeless triangle-free cubic graph of order ten with
positive resistance, hence resistance at least two by parity.
By \eqref{eq:tbound} this graph is $P$.

\emph{Length seven.}
There is just one mark, say at $0$. Positions $1,2,5,6$ are
unlinked and must all be chord ends by Lemma~\ref{lem:spare}(a),(c)
and equality. If all six unmarked positions are chord ends,
$G\in\mathcal H$. Otherwise, as chords span at least three steps,
the chords are $1,5$ and $2,6$, with exits at $3,4$.
Each exit leads to another cycle or to a vertex of degree two,
since any other end would contribute positive credit.
Change just one exit color, preparing its far end by a rotation
if linked or interchanging with a leaf edge otherwise. The two
exit colors now differ. Calling them $0,1$ in order, give the
cycle edges starting at $0,1$ the colors \texttt{0212021} and the
two listed chords the colors \texttt{10}. Recolor the leaf at $0$
accordingly. This removes a defect, a contradiction.

\emph{Length five.}
There are four links to a single partner. No longer partner can
have equality. Such a partner would have at least seven positions of degree
three. Indeed, if it had a mark, the four positions around the
mark and the four links would already give eight. No cycle
paying for a fully linked pentagon can have equality either.
The partner is therefore another pentagon with the same four
links. The linked runs, with successive images two apart, give
$P$ minus an edge, the word \texttt{0-142}. The two leaving edges
have distinct outside ends. Replace the pair by a single
degree-two vertex as in Lemma~\ref{lem:twoport}. The resulting
graph $H$ is simple, connected and bridgeless, since a cycle through
the cut becomes a cycle through the new vertex. It has $t-10$
vertices of degree three. Theorem~\ref{thm:main} on $H$ and the
two-port certificate give $\res(G)\le\res(H)+1$. By the induction hypothesis
$6\res(H)\le (t-10)+2$, even if a triangle is created. Hence
$6\res(G)\le t-2$, excluding equality.

\subsection{Reduction of triangles and completion}

\begin{proof}[Proof of Theorem~\ref{thm:beta}]
Both $\beta$ and $\res$ add over the pieces, the latter by
Corollary~\ref{cor:bridges}. Single vertices have both quantities
zero. Every other piece is connected and bridgeless with minimum
degree at least two, and $2\beta=t+2$ by summing degrees. We prove by
induction on the order of such a piece that $6\res\le t+2$,
classifying equality and $6\res=t$. The triangle-free case was
proved above, using induction only at the final two-edge cut.

We first check the claimed values on the listed graphs. Cycles
are three-edge-colorable. Giving the five links of $P$ one color
and alternating the others on each pentagon with one edge left
blank gives two defects. This lifts to $T$, and parity and
noncolorability give the reverse bounds in Section~\ref{sec:main}.
Also $\res(P-v)=1$ by Theorem~\ref{thm:sharp} and its proof.
Both $D$ and every member of $\mathcal H$ need a defect by the
matching size bound. The graph $D$ is the only five-vertex graph
with degrees $2,3,3,3,3$, as seen by complementation. It needs
only one defect since one can subdivide an edge of a three-edge-colored
$K_4$ and leave one half blank.

For $\mathcal H$ suppress the degree-two vertex if its neighbors
are nonadjacent. The result is $K_{3,3}$ or the triangular prism,
since its complement is a two-factor of order six. Both are
three-edge-colorable. The first has one edge orbit and the prism
has two. If the neighbors are adjacent, contract the triangle
containing the degree-two vertex to recover $D$. Indeed the two
outgoing edges have distinct far ends, since a common end would
separate the triangle and that common end from the other three
vertices by a bridge. A bridge in a seven-vertex
graph of the stated degrees is impossible, since the side missing
the degree-two vertex has at least five vertices and the other
needs at least three. Expansion lifts the one-defect coloring
of $D$. Thus the four members of $\mathcal H$ arise by subdividing
an edge of $K_{3,3}$, a triangle edge or a joining edge of the
prism, or by expanding the degree-two vertex of $D$. They have
zero, one, two and three triangles, respectively.

Now suppose a triangle has distinct outside neighbors at its
existing attachments. Apart from the triangle alone, it has two
or three attachments. Contract it, preserving simplicity and
bridgelessness and reducing $t$ by two. Every partial coloring
lifts without additional defects by Lemma~\ref{lem:triangle}.
Induction gives $6\res\le t$, and equality requires the contracted
piece to be $D$ or $P$. The original is then in $\mathcal H$ or
is $T$.

Otherwise we have a diamond $K_4-e$. The two tips may be joined,
giving $K_4$, or have no attachments, giving just the diamond.
Both graphs have resistance zero. One attachment would be a
bridge, and two to a common end give $D$ by bridgelessness.
With two distinct far ends replace the diamond and both attachments
by an edge between those ends. This reduces $t$ by four and may
temporarily create parallel edges. Every partial coloring lifts.
For a colored replacement edge copy its color to both attachments
and to the central diamond edge, alternating the other two colors
around the four-cycle. For a blank edge choose a color free at
one end and do the same, leaving the other attachment blank.

Whenever a double edge has two attachments to distinct far ends,
replace the doubled pair with its attachments in the same way,
reducing $t$ by two. The same lifting works, using the other two
colors on the parallel edges. These replacements preserve degrees
of surviving vertices and preserve bridgelessness, since any cycle
meeting the rest of the graph and the removed part uses both
attachments. Upon reaching a simple graph, induction gives
$6\res\le t-4+2<t$ for the original piece. A terminal graph with
two or three parallel edges alone is three-edge-colorable. The
only remaining outcome is a doubled pair with both attachments
to the same third vertex, which has no further edge by
bridgelessness. This graph has resistance one, two vertices of
degree three and one of degree two. Thus the original piece has
$t\ge6$ and resistance at most one. If $t=6$, the number of
degree-two vertices is still one, giving a member of $\mathcal H$.
This finishes the induction and the theorem.
\end{proof}
\subsection{A stronger bound for graphs with bridges}\label{sec:fourrank}

The cycle-rank bound improves if we count the five-vertex pieces
separately. The following reduction is useful because it needs
just one vertex of degree two.

\begin{lemma}\label{lem:fork}
Suppose a set $S$ induces a path $x,a,b,c$ with either or both
of $ab,bc$ optionally subdivided once. The vertices $a,b,c$
have degree three in the whole graph and all other vertices of $S$
have degree two. Then
\[
                    \res(G)\le \res(G-S)+1.
\]
\end{lemma}
\begin{proof}
We may always restore one deleted vertex at a cost of at most one.
Color the edges to be restored at their existing ends as pendant
edges. Among at most three edges we can make all but one distinct.
If three receive the same color, exchange it with another color on
the two-color path from one pendant end. This changes one or two
of the three. Identify the pendant ends at the restored vertex and
clear a repeated color if necessary.

Take a minimum coloring of $G-S$. Give the five cut edges colors
$\alpha,\lambda,\mu,\nu,\xi$ at their outside ends, as separate
pendant edges, in order at $x,a,b,c,c$. We try to restore all
of $S$ except one vertex with no cost. An edge to the one vertex
left out can be ignored until the last step.

If $\nu\ne\xi$, leave out $b$. Use on $xa$ a color other than
$\alpha,\lambda$. Any subdivision vertices left hanging can be
handled greedily. If $\nu=\xi$, try leaving out $c$. Again color
$xa$ avoiding $\alpha,\lambda$. At $a$ the continuation toward
$b$ gets the remaining color. With a subdivision of $ab$ we can
always finish the path to $b$ avoiding $\mu$. Without one we can
arrange the same unless
\[
            \alpha=\mu\ne\lambda,\qquad \nu=\xi .
\]
Indeed for $\alpha=\lambda$ we can choose either other color for
$ab$, and otherwise $ab$ must receive $\alpha$.

In this last case go back to the outside coloring. Interchange
$\alpha,\lambda$ on the path starting at the pendant edge of
color $\lambda$ at the second port. At most one other port
changes. If neither the first nor the third changes, the first
two now agree. If one of the first and third changes, those two
now disagree. Thus the exceptional pattern is gone. Finish as
above and restore the one vertex left out.
\end{proof}

\begin{theorem}\label{thm:fourrank}
Let $G$ be connected and subcubic. If $G$ has a bridge or is
not cubic, and $a$ of its pieces are isomorphic to $D$, then
\[
                     4\res(G)\le\beta(G)+a.
\]
In particular, for cubic graphs with a bridge,
$8\res(G)\le |V(G)|+2+2a$.
\end{theorem}
\begin{proof}
Induct on the order. At a bridge use additivity. It remains to
consider a noncubic bridgeless piece $H$ with some vertex of degree
two, since singletons are immediate. We may exclude $D$ itself.

Use the triangle reductions in Theorem~\ref{thm:beta}.
Contracting an exposed triangle decreases the cycle rank by one.
Reducing a diamond and any subsequent doubled edges decreases
it by at least two. These reductions do not increase the cost
when lifting a coloring, and preserve the presence of a degree-two
vertex, apart from the explicitly handled small cases. The rank
decrease covers even the extra unit if the reduced graph is $D$.
The terminal multigraph of resistance one has rank two, and
was reached at a cost of at least two units of rank. This settles
graphs with triangles.

Suppose then that $H$ is triangle-free. First consider a two-edge
cut with both shores of size at least two. Write $A,B$ for the
graphs on the two shores. They are connected by bridgelessness,
and $\beta(H)=\beta(A)+\beta(B)+1$. If their sets of words meet,
use Proposition~\ref{prop:smallcuts} and induction. Neither shore
can have a piece $D$. Otherwise one shore, say $A$, permits
only equal colors and the other only distinct colors, by color
symmetry. The two cut ends on $A$ must be distinct. Join them
to a single new vertex to obtain $A'$. The graph is simple and
bridgeless, as every cycle crossing the old cut projects to a
cycle through the new vertex. It cannot be $D$, since deleting
the vertex of degree two in $D$ leaves triangles. Also
$|V(A')|<|V(H)|$. By applying Proposition~\ref{prop:smallcuts}
twice we have
\[
 \res(H)=\res(A)+1+\res(B)=\res(A')+\res(B),\qquad
 \beta(H)=\beta(A')+\beta(B).
\]
Induction again gives the assertion.

There remains no two-edge cut except one isolating a single
vertex. Write $t$ for the number of vertices of degree three.
For $t\le4$, Theorem~\ref{thm:beta} gives resistance zero,
since $\beta=(t+2)/2\le3$ and $D$ is excluded.
Otherwise suppress all vertices of degree two, forming a cubic
graph $K$ on $t\ge6$ vertices. No two suppressed vertices were
adjacent, since they would give a forbidden cut. The graph $K$
has no loops by simplicity of $H$. Every nontrivial partition
of $V(K)$ has at least three edges across it, since a cut of size
at most two lifts to one in $H$, and neither shore of such a cut
of $K$ can be a single vertex. In particular $K$ has no parallel
edges, by considering the two ends of such edges.

Take a suppressed vertex $x$ and let $a$ be one endpoint of the
edge it subdivided. In $K$ choose a neighbor $b$ of $a$ along
another edge. Some neighbor $c$ of $b$ other than $a$ is not
adjacent to $a$. Otherwise $a,b$ and their two common neighbors
would give a cut of size at most two. Hence $a,b,c$ induce a
path. Removing these three vertices leaves $K$ connected, since
each component would require at least three of the five edges
leaving the path.

In $H$ take $S$ to consist of $x$, the three chosen vertices and
the subdivision vertices, if any, of the two path edges. This is
the induced path of Lemma~\ref{lem:fork}. Its complement is
connected, as any remaining subdivision vertices on edges leaving
the path are pendant there. The five cut edges and the $|S|-1$
internal edges give
\[
              \beta(H-S)=\beta(H)-4.
\]
Apply induction to $H-S$, which again has no piece $D$, and
restore $S$ by the lemma. This proves the theorem.
\end{proof}

\subhead{When is the bound tight?}
Write $B=P-v$, and put $q(H)=\beta(H)-4\res(H)$ for connected $H$.
We will use two facts about $B$. On its three ports a minimum
coloring realizes every non-rainbow word, meaning any triple
with at least two colors equal. In the hexagon model of
Section~\ref{sec:sharp}, list the six hexagon edges in forward
order, then the six edges from hexagon vertices to ports in
order of the hexagon vertex, starting at zero. For port words
\texttt{000} and \texttt{001} we can use \texttt{010102122231}
and \texttt{010201222113}, respectively. As before $3$ denotes
a defect. Rotate and permute colors to obtain all such words.
A rainbow word would restore $P$ at cost one.

In a simple cubic graph with no cut of size less than three and
order at least 12, different copies of $B$ are vertex-disjoint.
Indeed each uses all but three incidences on its nine vertices, so
the subgraph is induced and its vertex set has cut size three.
Two cuts of size three cannot cross. If their four regions are
nonempty, then the two opposite intersection regions have cut
sizes summing to at most six, with equality only when the other
two regions have no edges between them. Apply this to both
opposite pairs. All four regions have cut size three and there
are no diagonals, so the sizes of the four successive interfaces
alternate $s,3-s,s,3-s$. Each original cut would have even size.
Nested sets of the same order coincide. Finally, if two overlapping
sets cover the graph, the complement of the first lies inside the
second and has size from three to eight. Complete the second to
$P$ with a single vertex on its three ports. The same subset still
has cut size three. This is impossible in $P$, where every cut
of size three isolates a vertex. Indeed a shore of size $j\le5$
would have $(3j-3)/2$ edges. For $j=3,5$ this contradicts girth five.

\begin{prop}\label{prop:tight}
Equality in Theorem~\ref{thm:fourrank} holds exactly when
every piece is a single vertex, $D$, a member of $\mathcal H$,
or $B$.
\end{prop}
\begin{proof}
All listed pieces give equality, so use additivity and induction
to prove necessity. For a nontrivial bridgeless piece $H$ other
than $D$ we must have $q(H)=0$. A triangle reduction decreasing
rank by one could give equality only when it leads to $D$.
The terminal doubled pair of rank two and resistance one can
give equality only if the original had rank four. In both cases
$H\in\mathcal H$ by the proof of Theorem~\ref{thm:beta}.
We can therefore suppose that $H$ is triangle-free.

In the two-edge-cut argument a common word costs a unit of slack.
Without a common word, the shore that forces distinct colors
must itself have $q=0$. Its bridges lie in series between the
two terminals, since a bridge off that path would be a bridge
of $H$. Thus its pieces form a chain with two specified incidences
per piece, supplied by the cut edges and the bridges. By induction
only singletons and $B$ are possible, since a member of
$\mathcal H$ has room for just one extra incidence. A singleton
requires different colors at the two incidences. A copy of $B$
permits any pair. Hence equality of the two end colors is possible
for any such chain except a lone singleton. This contradicts the
choice of a nontrivial cut.

We are left with the graph $K$ and the paths $S$ used in the last
part of Theorem~\ref{thm:fourrank}. Write $r=\res(H)$. If $r=1$,
then $\beta(H)=4$, and the assertion follows from
Theorem~\ref{thm:beta}. Otherwise $r\ge2$ and $t=8r-2\ge14$.
For every choice of $S$, the smaller graph $H-S$ has $q=0$ and
resistance $r-1$. By induction its only pieces of positive
resistance are copies of $B$. Indeed a proper copy of a member
of $\mathcal H$ inside $H$ would have to meet the remainder by
a bridge. Each of the $r-1$ copies of $B$ uses nine vertices of
degree three in $H$, since two or fewer outgoing edges would
contradict the cut condition on $H$. These copies therefore
occur in $K$.

All copies of $B$ obtained this way in $K$ are disjoint, and
there are at most $r-1$ of them since $9r>t$. Thus the same
$r-1$ copies survive every deletion of $S$. Let $a,a'$ be the
ends in $K$ of the edge subdivided by $x$. All vertices within
two steps of $\{a,a'\}$ lie outside these copies. Indeed every
one occurs in some $S$, by starting at either end and using
a shortest path for a vertex at distance two. For distance
one we can complete the path as in the theorem. There are at
least six such vertices. The two ends have at least three
different neighbors outside the pair, since two common neighbors
give a cut of size at most two. If this gives just five vertices,
connectivity gives another at distance two. Now
$t\ge9(r-1)+6>8r-2$, a contradiction.
\end{proof}

\subhead{Sharpness and the cubic case}
For $k\ge2$ take a tree with $k$ leaves and every internal
vertex of degree three. Replace each leaf by a member of
$\mathcal H$ joined at its vertex of degree two. There are $k-2$
internal vertices. The order is $8k-2$ and the resistance is $k$.
We can replace any $a$ of these leaves instead by $D$, decreasing
the order by $2a$ and preserving the resistance. Thus every
correction term in the cubic bound is attained. Taking just
subdivisions of $K_{3,3}$ gives triangle-free examples with $a=0$.

For bridgeless cubic graphs of order greater than 14,
Steffen's bound~\cite{Steffen}, also recorded in~\cite[Section~2]{LMMS},
is $8\res(G)\le |V(G)|$. Theorem~\ref{thm:main} realizes this
bound with separation in the original graph. This earlier
numerical bound is not used in the preceding arguments.
\section{Verification and the bridge experiment}\label{sec:checks}

\subsection{Independent checks of the finite proof}
The table in Section~\ref{sec:dense} uses short words so that the
enumeration, its symmetries and the coloring witnesses can be checked
separately. The file \file{src/anchors.py} implements the four trees
in the proof and expands the resulting 66 words. The program
\file{src/dense.py} starts from a single link at each pair of orders,
without minimizing the separation of consecutive images. It tests each
window against the individual edges of the other cycle.
A separate program, \file{src/full_pairs.rs},
chooses both sets of linked positions with their initial positions
fixed, and tries every bijection on the remaining positions. It forms
the actual two-polygon graph, discards links between adjacent pairs
on both sides, and tests all edge pairs by intersecting closed
neighborhoods. It does not prune prefixes or quotient by reflections.
It examines $113\,913\,690$ dense placements before the adjacency
test and $23\,560\,448$ after it. The complete list of the 310
survivors is \file{proofs/words.txt}.

The checker \file{src/audit_local.py} compares this list with the
symmetry expansion of the table. It constructs all chord matchings,
giving 33 variants across the 16 rows, and checks the permutations or
the colors in \file{proofs/local.json}, including port constraints,
by all-pairs distances. It also checks the twelve expansions.
The program \file{src/read_tables.py} reads back the printed certificates,
including the chord orders and the map to $T$, and compares them with
the checked data. Both checks use only the Python standard library.

For the last gap in Section~\ref{sec:root}, \file{src/gaps.py} tries
all 560 placements satisfying the gap and adjacency conditions before
the two end-edge tests. It checks all allowed edge pairs by walks and
finds 60 placements in the four stated orbits. The program reads the
12 certificates of Table~\ref{tab:gaps} and checks all 24 combinations
of chords and boundary changes, including the unchanged colors on
chords of the first polygon.

\subsection{Formal verification}\label{sec:formal}

Lean~4.24.0 checks Theorem~\ref{thm:main} and the exact obstruction
statement for arbitrary finite graphs satisfying the hypotheses.
The project has no package dependencies beyond the Lean distribution.
The file \file{formal/Network.lean} states twelve results in the namespace
\file{Network.Subcubic}. The main three are \file{minimum_packing},
\file{characterization} and \file{gastineau_togni}. The theorems
\file{prescribed_packing}, \file{fixed_edges} and \file{bridge_packing}
treat Theorem~\ref{thm:pins}, Corollary~\ref{cor:prescribed} and
the simultaneous protection of all bridges. The theorems
\file{root_with_colors}, \file{fixed_with_roots} and
\file{specified_with_colors} prove Theorem~\ref{thm:root}
and the endpoint and color assertions of Corollaries~\ref{cor:assigned}
and~\ref{cor:specified}. The versions \file{root_packing},
\file{assigned_packing} and \file{specified_bridge} need no
prescribed colors or input coloring. The middle one of these three
uses a set of bridges.

\subhead{Statement}
The vertex and edge types each come with a list containing every
element exactly once. Each vertex has a list of at most three incident
edges, without repetition. Every edge belongs to exactly two such
lists, and two distinct vertices have at most one common edge.
Connectedness says that a nonempty set closed under adjacency contains
every vertex. Each exceptional graph is specified by an explicit
bijection of vertices preserving and reflecting adjacency with the
corresponding edge list. The fourth color is the empty option in
an assignment of optional ordinary colors. The predicate
\file{LinePacking} checks the three matchings and requires every
line-graph walk joining distinct fourth-color edges to have at least
four steps. In particular the walks use the original incidence lists.
The predicate \file{Optimal} compares the number of fourth-color
edges to the number of blanks of \emph{every} proper partial coloring.
The other predicate in the conclusion, \file{FullEnds}, gives the
original degree-three condition.

For the edge prescriptions, \file{ProperAway} ignores incidences
of edges in $S$. Those labels can be given arbitrary ordinary colors,
so the minimum cost for this predicate is exactly $\res(G-S)$.
The assumption \file{OffOptimal} on a proper input coloring says
its cost is already this small. The kernel proof splits each edge
of $S$ into two pendant edges and solves the resulting components.
It checks separation again after restoring $S$. A bridge is defined
by a cut consisting of that one edge. The proof that any subset of
bridges can be reinserted at no cost uses one color transposition
per bridge. For the extra separation the core predicate
\file{Avoid} excludes equality and adjacency with a special endpoint.
Two named vertices must be separated by a cut using only deleted
edges. Thus each remaining component can have at most one.

The optional file \file{interop/MathlibPacking.lean} proves the same
results for Mathlib's \file{SimpleGraph}. It converts incidence lists,
walks, counts and graph isomorphisms. Its cubic theorem takes colors in
\file{Fin 4} and uses \file{G.lineGraph.dist} directly. It also verifies
the bridge statements using \file{G.IsBridge}, reachability after
deletion, and distances \file{G.dist} before deletion. It checks
the relabelings from two explicitly listed graphs on a pentagon and a
pentagram, with the appropriate triangle expansion for $T$.

For Question~3.8 the theorem \file{above_twelve} treats $k=3$.
We treat $k\geq4$ separately in \file{interop/Sharpness.lean} by
constructing inflations of prisms. The theorem \file{question_3_8} verifies
connectedness, cubicity, unbounded order and the obstruction for
every $k\geq4$. Its local computation proves the need for an internal
defect and checks short routes to all three ports. The formal sum
uses $1+d(a)$ at each directed incidence, so each block contributes
seven. The theorem \file{bridgeless} constructs detours in the
prism examples. The more general \file{exact_counts} proves both
extremal assertions of Theorem~\ref{thm:sharp} for a connected
inflation described by a pairing of the ports, with no loops or
multiple edges in the base. It counts ordered pairs, so the optimum
count is $t$. Lean uses the finite marriage theorem to assign a
different external edge to each block. This is possible because
$k$ blocks meet at least $3k/2$ external edges.

The file \file{interop/CycleRank.lean} proves the inequality of
Theorem~\ref{thm:beta}, including the exceptions. Its version
of the counting proof cuts at bridges, handles diamonds in place
by counting the internal spokes of chorded pentagons, and gives
each cycle one third of a unit per shared external vertex of degree
three. To prove only
the inequality it suffices to maximize the number of defect cycles
having at least one mark. The final statement \file{bounded_packing}
combines the cubic bound, optimality and separation in Mathlib.
The file \file{interop/Bridgeless.lean} proves the sharper bound
$6\res(G)\le |V(G)|$ for bridgeless cubic graphs other than $P$,
identifying the pair of fully linked pentagons by an explicit model.
The classification of equality and one unit of slack is proved in
the text.

The file \file{interop/SmallCuts.lean} proves the formula in
Proposition~\ref{prop:smallcuts}, including both attainment
statements, allowing the two or three cut edges to meet.
The file \file{interop/AllCuts.lean} proves the partial-coloring
and resistance assertions of Theorem~\ref{thm:half} for arbitrary
cuts. In particular \file{CubicPacking.glue_masks} accepts an
arbitrary vertex set and a coloring proper away from the cut.
It verifies preservation of the exact internal defects on both
shores. The statement \file{CubicPacking.resistance_cut} uses
the cardinality of the crossing edge set of the input graph.

\subhead{Proof}
The proof pads by leaves, using an internal incidence model that
permits inactive labels during contractions. It constructs a minimum
coloring, derives its cycle system, proves the switching rules and
applies \file{Selection.Board.select}. This selection theorem works
on abstract cyclic orders. Its hypotheses are proved for the actual
positions of the defect cycles. The proof checks both the interference
test and the translations of distances through the graph reductions.

For dense pairs the proof derives the length bound, numbers the
cycles and shows that failure to separate implies the four-slot tests.
Induction on word extension and kernel evaluation give
\file{Packing.Dense.classification}. The chord construction is
proved to include the actual internal spokes of the pair. In addition
to checking the short table, the formal proof verifies certificates
for all 578 combinations of anchored word and chord matching. This
allows the application to use the actual labels in each orientation
without trusting a relabeling program. The local Boolean checks are
proved sufficient to insert the colors, reduce to the two-port case,
or identify an exceptional graph. The proof also checks triangle
contraction, the twelve expansions, the induction on the smaller
graph and the removal of the padding. In \file{Packing/Incidence.lean}
the proof justifies a faster test for ordinary colors by masks of
occupied vertices. For the exceptions Lean checks that at most
one special edge is possible. It verifies an exhaustive search by
ordinary incidence masks after allowing a single blank at each
possible position and transfers the result to the input model.

For Theorem~\ref{thm:root} Lean also verifies the two extra switches,
the rank argument with fixed leaf colors, the alternative choices on cyclic
orders and the reduction to pentagonal partners. The last test,
\file{no_gap}, handles the oriented gap cases and their chord
variants. It includes the effect of the interchange outside the
two cycles. The program \file{src/export_gaps.py} builds the data
for this proof from the printed table.

The finite evaluations use kernel reduction. Lean reports only
propositional extensionality, classical choice and quotient soundness
as axioms for the final results. We also used \file{formal/Replay.lean}
to replay the core project over a fresh environment with Init and Std.
This second pass through the same kernel checked $3\,293$ safe total
declarations, including $2\,170$ theorems. It omitted eleven unsafe
or partial auxiliaries and found no added axioms.
The proof does not use SAT output or the census.
For a check with a different implementation, we exported the
twelve main theorems and their dependencies with \file{lean4export}
and checked them in Nanoda, a Rust checker for Lean proof terms.
A second export included the Mathlib interface, the cycle-rank
and bridgeless inequalities, the inflation theorems, and the cut
theorems. The independent checker accepted $6\,445$ declarations
for the first export and $12\,038$ for the second. The export driver
in \file{src/external.py} checks the presence of each specified
theorem and restricts the permitted axioms to the same three.
The printed statements in \file{log/mathlib-statements.txt} allow
comparison to the intended mathematics.
The algorithms and time bounds, the census, the experimental
programs, the classification of near equality, the stronger bound
in Section~\ref{sec:fourrank} and the sharpness examples of
Theorem~\ref{thm:halfsharp} are outside the formal claim.
The numerical line-distance consequences across a bridge in
Corollary~\ref{cor:specified} follow in the text from the formal
endpoint bounds.

\subsection{Experiments on graphs with bridges}

\subhead{An example of transfer}
Take $P$ minus a vertex, and attach a separate copy of $K_{3,3}$
with one edge subdivided to each of the three degree-two vertices,
using bridges to the subdivision vertices. The resulting cubic graph
has 30 vertices. Each branch needs a defect, since its ten edges
could not fit into three matchings of size at most three. The
nine-vertex core also needs a defect. In a three-edge-coloring,
each color would miss an odd number of vertices, so the three missing
colors at the attachments would be distinct, giving a three-edge-coloring
of $P$ after reinsertion.

The entry \texttt{transfer} of \file{proofs/switches.json} attains the
lower bound four. In its numbering the core cycle is
$(5,0,1,2,7)$ of type $X$. Positions $2,7$ meet different $Z$-cycles
through centers $3,4$ at positions $22,29$ respectively. Exchanging
at $4$ after preparation makes $3$ a position of the changed core cycle,
turning $3,22$ into a link. This illustrates the switch before imposing
any type order. The conditional conclusion about a witness two steps
away is unnecessary for this example.

\subhead{A census with a root constraint}
This experiment preceded the proof of Theorem~\ref{thm:root}.
It gives a separate verification on all sides of order at most 19,
together with their exact resistance distribution by construction.

\begin{prop}\label{prop:census}
The three constructions below cover all sides through order 19.
With one input per isomorphism class at each cubic order, their
resistance counts, including multiplicities, are those of
Table~\ref{tab:sides}. Every recorded optimum can be attained with
all special endpoints at distance at least two from the root.
\end{prop}
\begin{proof}
Use the following three constructions. They may generate repeats.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Subdivide any edge of a connected cubic graph of order $s-1$.
\item Expand the root of a side of order $s-2$ into a triangle, giving
the two old incident edges distinct ends on it. Its third vertex is
the new root.
\item Join the root of a side of order $s-4$ by an edge to one
degree-two vertex of a disjoint $K_4$ minus one edge. The other
degree-two vertex becomes the new root.
\end{enumerate}
To reverse, suppress the root when its neighbors are nonadjacent.
Otherwise these neighbors form a triangle with it. If their external
neighbors differ, contract that triangle. If they coincide, this fourth
vertex has just one further edge. Removing all four vertices gives
the smaller side of (c). Each inverse preserves simplicity and
connectedness, proving coverage inductively.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$s$& Cubic inputs at $s-1$& Side occurrences & $\res=1$ & $\res=2$ & $\res=3$\\
\midrule
5 &1&6&6&0&0\\
7 &2&24&24&0&0\\
9 &5&90&90&0&0\\
11&19&399&398&1&0\\
13&85&2\,019&2\,014&5&0\\
15&509&13\,107&13\,065&42&0\\
17&4\,060&112\,566&112\,236&327&3\\
19&41\,301&1\,240\,800&1\,238\,197&2\,581&22\\
\bottomrule
\end{tabular}
\caption{Side occurrences by resistance, including repetitions by
construction. All witnesses meet the stronger root condition.}
\label{tab:sides}
\end{table}

The cubic inputs in Table~\ref{tab:sides} were checked as described
below. For each of the $1\,369\,011$ side occurrences,
\file{src/bridge.rs} saves the edge colors in lexicographic edge order.
The file \file{src/verify_bridge.py} independently reconstructs each
occurrence and checks matching incidences, all forbidden endpoint
distances, and the root constraint.

For optimality, put $s=2h+1$. A side has $3h+1$ edges, so three
matchings of size at most $h$ leave at least one defect. For a
witness of size $r=2$ or $3$, any better partial coloring would
color at least $3h+1-(r-1)>3(h-1)$ edges. One of the three
matchings would have size $h$. The checker \file{src/lower.py}
enumerates all such matchings $M$ by choosing the one missed vertex,
then pairing the first remaining vertex in turn with each remaining
neighbor and recursing.

Only the missed vertex can have degree three in the complement of
$M$. If it does, one incident edge must be dropped, so try each
such edge and charge one deletion. In the remaining union of paths
and cycles exactly one more deletion per odd cycle is necessary and
sufficient for two colors. For each $M$ the total charge is at
least $r$. In all, the check examined $460\,394$ near-perfect
matchings. The lower bound imposes no separation or root condition.

Joining two sides requires only permuting the ordinary colors to
align the missing colors. Across the chosen bridge, special endpoints
on different sides are at distance at least $2+1+2=5$. Restriction
to the two sides proves optimality of the joined solution.
The four order-24 splits are $5+19$, $7+17$, $9+15$, and $11+13$.
\end{proof}

\subhead{Checking the cubic inputs}
Here is a direct coverage argument for \file{src/cubic.rs}. Begin with
$K_4$. A graph with a bridge is obtained by joining smaller sides.
For a bridgeless graph with a triangle having three distinct external
neighbors, contract the triangle. Its inverse is included by subdividing
two incident edges and joining the two new vertices. For a triangle-free
graph delete any edge and suppress its two ends. No multiple edge is
created, and the graph stays connected. Its inverse uses the same
construction on two distinct edges.

Otherwise there is a diamond, a $K_4$ minus an edge, unless the graph
is $K_4$ itself. The two tips have distinct external neighbors $x,y$,
since a common one would have a bridge as its third edge. If $x,y$
are nonadjacent, replace the diamond and its incident edges by $xy$.
The generator includes the inverse. If $xy$ exists, delete $xy$ and
suppress $x,y$. At each of these vertices the remaining neighbors are
nonadjacent, since one is a tip with all other neighbors internal to the
diamond. The two suppressed edges are distinct, and bridgelessness
guarantees connectedness after the initial deletion. This finishes
the induction. Suppression of an edge's two ends in the triangle-free
case also gives two distinct edges, since the ends have no common
neighbor.

We used a second, labeled count as a safeguard. Let $A(a,b,c)$ count
simple graphs on specified labels with residual degrees $1,2,3$ in
the indicated multiplicities, ignoring degree-zero labels. Set
$A(0,0,0)=1$. Remove a fixed label of largest positive degree $d$,
leaving counts $a',b',c'$. Sum
\[
 \binom{a'}i\binom{b'}j\binom{c'}k
 A(a'-i+j,b'-j+k,c'-k)
\]
over feasible $i+j+k=d$. This chooses the neighbors of the removed
label exactly once. For the connected labeled cubic count $C_n$,
separating the component of one specified label gives
\[
 C_n=A(0,0,n)-\sum_{\substack{4\le j<n\\ j\ \mathrm{even}}}
 \binom{n-1}{j-1} C_j A(0,0,n-j).
\]
For each even order from four through 18 the lists are pairwise
nonisomorphic by a second canonical labeling (BLISS), with
automorphism orders checked by VF2. In every case
$\sum_G n!/\lvert\Aut(G)\rvert=C_n$.
At order 18 this is $187\,663\,723\,374\,359\,232\,000$ labeled graphs.
The side check needs no isomorphism filtering.

\subsection{Counting the order-24 graphs}\label{sec:count24}

The side certificates suffice for Proposition~\ref{prop:census}.
We also determined the number of graphs they cover at order 24,
counting a graph with several bridges just once.

\begin{prop}\label{prop:24}
There are $1\,590\,900$ isomorphism classes of connected simple
cubic graphs on 24 vertices having a bridge. The minimum number
of special edges in a \pk-packing edge-coloring is two for
$1\,588\,708$ classes, three for $2\,185$ classes and four for
the remaining seven. Table~\ref{tab:24} refines these counts.
\end{prop}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Bridges & $\res=2$ & $\res=3$ & $\res=4$ & Classes & Labeled graphs \\
\midrule
1 & $1\,550\,346$ & 2 & 0 & $1\,550\,348$ & $212\,561\,622\,238\,155\,251\,019\,678\,720\,000$\\
2 & $37\,486$ & 94 & 0 & $37\,580$ & $1\,646\,449\,508\,182\,213\,859\,604\,480\,000$\\
3 & 864 & $1\,956$ & 1 & $2\,821$ & $41\,721\,115\,638\,944\,901\,519\,360\,000$\\
4 & 12 & 131 & 1 & $144$ & $666\,800\,259\,870\,537\,112\,320\,000$\\
5 & 0 & 2 & 5 & $7$ & $8\,482\,692\,992\,446\,632\,960\,000$\\
\midrule
Total & $1\,588\,708$ & $2\,185$ & 7 & $1\,590\,900$ & $214\,250\,468\,144\,929\,272\,764\,547\,840\,000$\\
\bottomrule
\end{tabular}
\caption{The bridge census at order 24. The three resistance columns
count isomorphism classes. The total number of classes agrees with
Haythorpe~\cite[Table~1.1]{Haythorpe}.}
\label{tab:24}
\end{table}

\begin{proof}
For each split $s+(24-s)$ take representatives on the smaller side
and all occurrences on the larger side. Join the two roots. Compute
an isomorphism class of the resulting graph with the joining edge
undistinguished. Keep the first occurrence of each class. The file
\file{results/bridges24.tsv} gives $s$, both zero-based side indices,
the bridge count and the automorphism order in each case. Thus every
representative has a reconstructible optimal coloring by
Proposition~\ref{prop:census}. We added the two side costs,
and separately reconstructed the joined colorings and checked them
by line-graph walks.

For an independent count use $p$ numbered external incidences, called
ports, on $n$ specified vertices. A vertex may carry several ports.
Its ordinary degree plus its number of ports must be three. The number
of such simple graphs, allowing disconnection, is
\[
 T(n,p)=\sum_{\substack{a+b+c+d=n\\b+2c+3d=p}}
 \frac{n!}{a!\,b!\,c!\,d!}\,
 \frac{p!}{2^c6^d}\, A(c,b,a).
\]
Here $a,b,c,d$ count the vertices with zero, one, two and three
ports. The two coefficients choose the sets of vertices and distribute
the ports. The four residual degrees are $3,2,1,0$.

Let $B_k(n,p)$ count the connected objects with a distinguished
\emph{set} of $k$ bridges. For $k=0$ subtract from $T(n,p)$ the sum
\[
 \sum_{m=1}^{n-1}\sum_{q=0}^p
 \binom{n-1}{m-1}\binom pq B_0(m,q)T(n-m,p-q),
\]
again separating the component of the first vertex. For $k>0$,
\[
 kB_k(n,p)=\sum_{m=1}^{n-1}\sum_{q=0}^p
 \binom{n-1}{m-1}\binom pq
 \sum_{i=0}^{k-1} B_i(m,q+1)B_{k-1-i}(n-m,p-q+1).
\]
Indeed distinguish one marked bridge and cut it. Put the side
containing the first vertex first. On each side one additional named
port records the cut endpoint. The other marked bridges remain
bridges, and joining any such two sides is the unique inverse.
This also explains why the inner sum needs no ordering factor.

Writing $b_r$ for the number of connected labeled cubic graphs on 24
vertices with exactly $r$ bridges, we have
$B_k(24,0)=\sum_{r=k}^{23}\binom rk b_r$.
Solve in descending order from $k=23$ to $1$. The resulting nonzero
values are exactly those in the last column. We verified that the
representatives are pairwise nonisomorphic by BLISS and checked each
bridge count and each automorphism order, using VF2 for the latter.
For each $r$ their sum of $24!/\lvert\Aut(G)\rvert$ is $b_r$.
Thus the labeled count verifies coverage independently of the
generation procedure.
\end{proof}

\subhead{The seven graphs of resistance four}
Theorem~\ref{thm:beta} also counts the seven graphs without any
enumeration of the other graphs. Recall that $D$ is $K_4$ with one
edge subdivided. Attach a copy of $D$ by a bridge
at its subdivision vertex whenever a five-vertex branch is specified.
Start with one of the following graphs, completing its indicated
degrees to three by attaching branches.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Take $P-v$ and attach three five-vertex branches, one at
each port.
\item Take a square and attach a five-vertex branch at each vertex.
\item Take a triangle with one pendant edge. Attach five-vertex
branches, two at the pendant vertex and one at each triangle vertex
of degree two.
\item Take a single edge and attach two branches at each end.
Three branches have five vertices. The fourth is one of the four
seven-vertex sides in $\mathcal H$.
\end{enumerate}
Indeed $\beta=13$, so at resistance four the difference in
Theorem~\ref{thm:beta} is one. A cubic piece would be the whole
graph, excluding $P,T$. In the tree of pieces, the vertices for
$D$ and for a member of $\mathcal H$ are leaves. Singletons and
$P-v$ have degree three, and a cycle of length $h$ has degree $h$.
A piece $P-v$ requires three copies of $D$ and leaves no room for
singletons, giving (a). A cycle requires four copies of $D$ and
$4-h$ singletons, giving (b) and (c). A piece in $\mathcal H$
requires three copies of $D$ and two singletons, giving (d).
The four choices in (d) have different triangle counts. In the
other cases the orders of the pieces already distinguish the
graphs. The same theorem gives resistance four in every case.

For a separate
check, \file{proofs/extreme24.tsv} gives the seven graphs and their
four-edge witnesses. The program \file{src/extremal.py} verifies the
colorings and the component descriptions after testing each edge
individually for being a bridge.

\subsection{Exact solver and reproducibility}
For each edge the Boolean encoding uses four variables and exactly
one true variable. Distinct incident edges cannot both take the same
ordinary color. A pair at line-graph distance at most three cannot both
take the fourth color. These clauses in both directions express
precisely the required coloring. On the two exceptions a second program
compares the input edge lists to the pentagon and pentagram model and
its triangle expansion. It reconstructs every clause from the
incidence and closed neighborhoods of endpoints and checks each
proof addition by unit propagation after negating the proposed clause.
Deletion hints are ignored and the last checked addition is empty.
There are 300 clauses and 585 additions for $P$, and 387 clauses and
1260 additions for $T$. The direct argument in Section~\ref{sec:main}
is independent of these computations.

We also compared satisfiability to direct enumeration of the fourth
class followed by a three-color search on the remaining edges. The
224 inputs comprise the connected simple subcubic graphs of orders
two through seven in the NetworkX atlas, followed by the cubic lists
of orders four through twelve. Some inputs occur in both collections.
The three tests on each graph allowed the fourth color everywhere,
nowhere or away from the edges at vertex zero. All 672 decisions agreed.

\subhead{Constructive check}
The program \file{src/construct.py} implements the conversion of
Theorem~\ref{thm:algorithm}. Starting with all edges blank on the
$45\,982$ cubic inputs through order 18, it reported precisely the two
exceptions and produced $45\,980$ packings. Each color string is
stored in the same order as its graph in the cubic list.
The independent checker \file{src/verify_construct.py} constructs
line-graph adjacency lists and checks all walks up to length three
from each special edge by successive neighborhood expansion.
It checks the two negative outputs by explicit isomorphism to the SAT
instances. Tests with prescribed colors also exercise the local
reductions and check the input budget, including all six ordered
distinct boundary assignments for each oriented two-port case.
As a further test we used \file{src/challenge.py} on 591 graphs with
both blank and partially colored starts. This includes random instances
through order 500, repeated triangle expansions, and open and closed
chains of copies of $P$ and $T$ with one edge removed from each copy.

For the boundary theorem we used \file{src/test_boundary.py} to
enumerate the possible sets of absent colors at minimum cost. We
tested all nonempty connected subcubic graphs in the atlas through
order seven and all connected results of deleting a vertex, an edge
or two edges from a cubic input of positive resistance through order
14. Counting repeats this gave $148\,033$ feasible patterns on
$8\,746$ inputs. For each pattern the program gave one corresponding
minimum coloring to \file{src/boundary.py} and verified the output
by line-graph walks and by checking the missing colors at every
deficient vertex. On the same inputs, \file{src/test_joint.py}
compares the set of all feasible patterns to the patterns realizable
by optimal packings avoiding a chosen closed neighborhood, for every
possible deficient root. It also checks the constructive outputs.
There are $554\,227$ pattern and root combinations.

We also tested \file{fix_edges} in \file{src/boundary.py}.
The program \file{src/test_fixed.py} computed unrestricted optima
before and after every one- and two-edge deletion on the 41 cubic
inputs of positive resistance through order 14. Of 834 single
deletions, 41 preserved resistance, as did 22 of 8115 double deletions.
In each such case we checked the prescribed colors, the absence of
special edges at their endpoints, optimality and separation. These
include 14 cases where the graph remained connected. A second test
fixed all bridges simultaneously on the $1\,655$ cubic inputs with
a bridge through order 18, using the stored minima. With the prescribed
colors we also tested every assignment of one deficient root to each
remaining component. This gave 108 assignments for the single and
double deletions above, and $1\,730$ for deletion of all bridges.

For the rooted algorithm, \file{src/test_rooted.py} tests all 560
placements above and exercises the local improvements on 48 inputs
with prescribed exterior paths and colors. For the same small graphs
as in the boundary test we used each possible root, starting both
blank and with one minimum partial coloring. This gave $31\,404$
graph and root choices, counting repeats. The tests also cover
all $1\,369\,011$ side occurrences through order 19 with both
starts, and 153 larger examples through
order 513.

Finally \file{src/test_bridge_roots.py} checks the implementation of
Corollary~\ref{cor:bridgealg}. It identifies bridges by edge deletion,
compares these to the algorithm's depth-first search and checks all
vertex distances by the Floyd--Warshall algorithm. We tested each of
the $1\,739$ choices of a bridge on the cubic inputs through order 18,
with both starts and also with prescribed colors. On the seven graphs of resistance four at order 24
we tested all 32 choices of a bridge and all 264 assignments of one
root per component over all nonempty subsets of bridges. The file
\file{proofs/bridge_roots24.tsv} records two optimal packings per
specified bridge, the second with the bridge colors retained.

A separate run of \file{src/optimal.rs} gives minimum-size witnesses
for all $45\,980$ positive cubic inputs. These are in the
\file{.min} files, while the outputs from blank starts are in
the \file{.pack} files. The same matching check applies to a cubic
input on $2h$ vertices. Every recorded optimum has size at most
three, so any better partial coloring would use more than $3(h-1)$
ordinary edges and contain a perfect matching. The complement
is a union of cycles. The search examined $27\,175$ perfect matchings
and verifies the minima independently of the conversion algorithm.

\subhead{Graphs with degrees two and three}
We separately tested Theorem~\ref{thm:beta} on all $1\,142\,786$
connected simple graphs of orders three through sixteen with degrees
in $\{2,3\}$. At fixed order generate in increasing order of the
number of degree-two vertices. If two of these vertices are
nonadjacent, adding the edge between them gives an earlier graph,
so the reverse step is just deletion of a $3$--$3$ edge.
Otherwise they form a clique. With zero or one such vertex we
already have the cubic or side lists. With three the graph is
a triangle. With two, suppress one of them if its neighbors are
nonadjacent, giving a side. Otherwise remove the triangle and its
single outgoing edge to recover a smaller side.

At order $n$ with $d$ vertices of degree two the labeled total is
$\binom nd A(0,d,n-d)$. Subtract disconnected graphs as before by
the size of the first component and the number of degree-two
vertices it contains. The generator \file{src/rank.rs} and checker
\file{src/verify_rank.py} agree with this count in every layer
after checking distinctness and automorphisms with BLISS and VF2.
The checker verifies the packing witnesses and searches separately
for partial three-edge-colorings with fewer blanks, with unrestricted
deletions. It tests both directions of the two classifications
after computing bridges. The run is included in \verb|--stress|
and reconstructs its certificates in the scratch directory.

On the same inputs, \file{src/test_rank_construct.py} exercises
the conversion twice on each of the $1\,142\,784$ positive cases.
Starting blank, it attained the optimum on $1\,078\,148$ inputs.
Starting from a minimum partial coloring it attained the optimum
on all inputs. The test includes $70\,133$ additional trials with
prescribed colors and a root. The program \file{src/fourrank.py}
checks Theorem~\ref{thm:fourrank}, its equality criterion, and the
five-edge argument of Lemma~\ref{lem:fork}.

\subhead{Cuts}
On the $4\,681$ connected cubic inputs through order 16
the program \file{src/smallcuts.py} tested $92\,772$ vertex
bipartitions with two or three crossing edges. It found excess
one for 578 of the $2\,287$ two-edge cuts and $5\,734$ of the
$90\,485$ three-edge cuts. For arbitrary cut sizes
\file{src/test_glue.py} tested \file{src/glue.py} twice on all
$4\,354\,248$ unordered bipartitions through order 14, including
the empty shore. It starts with a minimum coloring, then adds
random blanks for a second input, using seed $171110906$ for
edge order, orientation and blanks. It checks all ordinary
incidences, preservation of the internal blank sets and the
bound on the cut. It made $172\,625$ paired interchanges.

{\raggedright The examples of Theorem~\ref{thm:halfsharp} for
$k=4,\ldots,21,\allowbreak 32,33,\allowbreak 64,65,\allowbreak 128,129$ are in
\file{proofs/cut_examples.json}. The separate verifier
\file{src/verify_cut_examples.py} checks each shore,
the matching cut, the coloring before conversion and the
optimal packing. It verifies edge connectivity by integral
flows of value three from one vertex to every other vertex.
It also checks the girth and exhausts ordinary colorings on
each of the two types of disjoint induced obstructing subgraphs.\par}

\subhead{Commands}
For a short reproduction of the finite proof use the following
commands from the distribution root with Python~3.12, Rust and Lean~4.24.0.
\begin{quote}\small
\begin{verbatim}
python src/dense.py
rustc --edition 2021 -O src/full_pairs.rs -o full_pairs
./full_pairs
python src/anchors.py
python src/audit_local.py
python src/read_tables.py
python src/gaps.py
python src/export_gaps.py --check
python src/check_unsat.py
python src/sharp.py
python src/verify_cut_examples.py
python src/test_boundary.py
python src/test_joint.py
python src/test_fixed.py
python src/test_rooted.py
python src/test_bridge_roots.py
python src/verify_construct.py
python src/lower.py
python src/verify_bridge.py 19
python src/verify24.py
python src/extremal.py --compare
cd formal
lake build
lake env lean --run Replay.lean
\end{verbatim}
\end{quote}
These Python checks require no external packages. On Windows use
\file{full_pairs.exe}. The distribution includes a complete command
file \file{reproduce.py} for the independent census, solver runs,
formal proofs and manuscript build. In particular, \file{src/verify24.py}
alone checks the labeled count identities. Add \verb|--independent| to
reconstruct the graphs, verify their packings and rerun BLISS and VF2
with the Python package \file{igraph}.
\paragraph{Contribution and disclosure.} Suhanraj Thirumal directed the project. OpenAI Codex carried out the mathematical investigation, proof discovery, formalization and automated checks, and generated the manuscript. Suhanraj Thirumal checked and understood part of the mathematical contribution. The automated checks do not constitute human peer review. This work is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}